\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Junmin Yan},pdftitle={Cubic and quartic equations over Euclidean domains with prescribed congruence quotients}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\oQ}{\overline{\Q}}
\newcommand{\GG}{G_{\Q}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cO}{\mathcal O}
\newcommand{\St}{\mathcal S}
\newcommand{\Et}{\mathrm{Ex}_{\Z}}
\newcommand{\htp}{\mathrm{HTP}_{\Z}}
\newcommand{\At}{A^{\mathrm{at}}}
\newcommand{\Ac}{A_3^{\mathrm{at}}}
\newcommand{\Ap}{A^{+}}
\newcommand{\eqm}{\equiv_{\mathrm m}}
\newcommand{\lem}{\leq_{\mathrm m}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ker}{\operatorname{ker}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Gen}{\mathsf{Gen}}
\newcommand{\Mod}{\mathsf{Mod}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\Zp}{\Z_p}
\newcommand{\Qp}{\Q_p}
\newcommand{\hto}{\dashrightarrow}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\title[Cubic and quartic equations over Euclidean domains]{Cubic and quartic equations\\ over Euclidean domains\\ with prescribed congruence quotients}
\author{Junmin Yan}
\address{School of Mathematics and Statistics, Wuhan University,\hfil\break Wuhan 430072, China}
\email{glorysensitives@gmail.com}
\begin{abstract}
We construct computable Euclidean domains in which the solvability
problems for single cubic and single quartic equations have any prescribed pair $\mathbf a\le_T\mathbf b$ of computably enumerable
Turing degrees.
All coefficients are rational integers. Every congruence quotient
$R/mR$ for $m\ge1$ is canonically $\Z/m\Z$, and the fraction field is formally real
and regular of transcendence degree one over $\Q$. For affine equations with smooth projective plane closure,
the cubic and quartic degrees can even be prescribed independently.
We determine the many-one degrees for unrestricted arity and for the
existential theories of the ring and its fraction field. The proof separates two families of genus-one torsors by their
periods and uses curve sections preserving local integrality and all
maps to elliptic torsors. For ternary cubics we also relate uniform
decision across rings to failures of the integral Hasse principle.
\end{abstract}
\maketitle

\section{Introduction}

For an integer polynomial $F(x,y,z)$ of total degree three, what information
about a ring $R$ determines whether $F$ has a zero in $R^3$?
The question arose here from the surfaces
\[
                    x^2+y^2+z^2-xyz=k .
\]
Even when every congruence modulo a positive integer is soluble, an integral
point can fail to exist. We keep all these congruences fixed and vary the
ring. Two phenomena then occur together. On smooth projective cubic
surfaces the rings constructed below give the same answer. On certain
smooth affine surfaces with singular projective closure, their answers can
encode any computably enumerable set.

A second distinction occurs between degrees three and four. There are
two computable Euclidean domains in which \emph{exactly the same}
polynomials of degree at most three with integer coefficients have a
zero, for every number of variables. This common problem is decidable. Over one of
the rings the entire existential theory is decidable, whereas over the
other even the equations
\[
                              x^4-2y^2=p
\]
with a prime parameter have a computably enumerable complete solvability
problem. For smooth projective plane curves the comparison is more precise.
The two smooth plane problems, in degrees three and four respectively,
can have incomparable Turing degrees.

We use the language of rings with $0,1$. All input polynomials have
coefficients in $\Z$. In particular no transcendental element is named.
For a characteristic-zero domain $D$ write
\begin{align*}
  \cT(D)&=\{F\in\Z[x,y,z]:\deg F=3,\ F(D^3)\ni0\},\\
  \cP_d(D)&=\{F\in\Z[x_1,\ldots,x_s]:s\ge1,\ \deg F\le d,\
                                      F(D^s)\ni0\}.
\end{align*}
For an affine equation over $\Z$, $X_F(D)$ always denotes the set
of zeros in $D$ of the displayed equation, using the indicated integral
model. The arity in the second definition is part of the input.
Write $\htp(D)$ for the unrestricted single-equation problem and
$\Et(D)$ for the set of true existential sentences, allowing negation
in the quantifier-free part. We fix effective encodings throughout.
The symbols $\lem$ and $\eqm$ denote computable many-one reducibility
and equivalence.

Put $\N=\{0,1,\ldots\}$. For $A\subseteq\N$, let $\At$ be the truth set
of the expressions $\bot,\top$ and $P_i$ for $i\in\N$, interpreted by
$P_i\Longleftrightarrow i\in A$. Let $\Ap$ be the truth set obtained by
also allowing finite conjunctions and disjunctions. Constant answers are
included to cover $A=\varnothing,\N$ uniformly.
If $A$ is nonempty and proper, $\At\eqm A$. Separate its even and
odd positions by writing
\[
              A_3=\{i:2i\in A\},\qquad A_2=\{i:2i+1\in A\}.
\]
The subscripts refer to periods of the torsors used below. Thus
$A=A_3\oplus A_2$ is the usual computable join.

\begin{theorem}\label{main}
Uniformly from an enumeration index for a computably enumerable set
$A$ one can construct a computable Euclidean domain $R_A$ of
characteristic zero and its computable fraction field $K_A$ with the
following properties.
\begin{enumerate}
\item Every nonzero ideal has a unique positive integer generator.
The natural maps $\Z/m\Z\to R_A/mR_A$ are isomorphisms for all $m\ge1$.
Divisibility and Euclidean division are computable. The field $K_A$ is formally real, the extension
$K_A/\Q$ is regular, and $\trdeg_{\Q}K_A=1$.
\item For $D=R_A$ and $D=K_A$ one has
\begin{align}
 \cT(D)\ \eqm\ \cP_3(D)&\ \eqm\ \Ac,\label{cubdeg}\\
 \cP_4(D)\ \eqm\ \htp(D)\ \eqm\ \Et(D)&\ \eqm\ \Ap.\label{quartdeg}
\end{align}
The reductions can be chosen independently of $A$.
The upper reduction in \eqref{cubdeg} uses only $A_3$, so the actual
cubic truth sets are independent of $A_2$. There are a fixed polynomial
$G(t,x,y,z)$ and computable sequences of positive integers $r_i$ and
primes $p_i$ such that
\begin{align*}
 G(r_i,x,y,z)=0\text{ has a solution in }D&\ \Longleftrightarrow\ i\in A_3,\\
 x^4-2y^2=p_i\text{ has a solution in }D&\ \Longleftrightarrow\ i\in A_2 .
\end{align*}
\item For each of these two structures $D$,
\begin{equation}\label{indep}
             \St_3(D)\equiv_T A_3,\qquad \St_4(D)\equiv_T A_2 .
\end{equation}
These are independent prescriptions. The lower bound for $\St_4$
holds already for $x^4-2(y^2+8)^2=p_i$. The sequence $(p_i)$ has
relative density $165/4096$ in the primes and begins with $97$.
\item The problem $\cP_2(D)$ is uniformly decidable. For a ternary
cubic with smooth projective closure, solubility in $R_A$ is equivalent
to solubility in $\Zp$ for every prime $p$. This last condition is
decidable uniformly in the coefficients.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{twodegrees}
For every pair of computably enumerable Turing degrees
$\mathbf a\le_T\mathbf b$, there is a ring as in Theorem~\ref{main}
such that both the ring and its fraction field have cubic degree
$\mathbf a$ and quartic degree $\mathbf b$. The degrees are already
attained with two variables for equations of degree at most three
and at most four, respectively.
\end{corollary}
\begin{proof}
Choose $A_3,A_2$ of degrees $\mathbf a,\mathbf b$. The Turing degrees
of $\Ac$ and $\Ap$ are $\mathbf a$ and
$\mathbf a\vee\mathbf b=\mathbf b$. The cubic used below depends on
$x+z$ and $y$, so we may put $z=0$ in its lower reduction.
The quartic lower reduction uses only $x,y$.
For the example in the introduction take $A_3=\varnothing$ and
compare $A_2=\varnothing$ with $A_2$ the halting set.
\end{proof}

The many-one equivalences in \eqref{quartdeg} allow unbounded arity. Even when $A_2=\varnothing$ the passage from degree three
to four can strictly increase the many-one degree while preserving
the Turing degree (Proposition~\ref{strict}).

Here is the geometric assertion on which the dimension bound rests.
A variety in this paper is quasi-projective. For a smooth geometrically
integral variety $Y/\Q$ and a finite list $\mathbf f$ of regular functions,
put
\[
 \mathcal L_p(Y,\mathbf f)=
 \{y\in Y(\Qp): f(y)\in\Zp\text{ for every } f\in\mathbf f\}.
\]
Call $(Y,\mathbf f)$ locally soluble if all these sets are nonempty.
In the main construction we also require $Y(\mathbb R)\ne\varnothing$,
with no integrality condition at infinity. We will specify when this
additional condition is omitted. For brevity, in statements involving
local solubility we use either convention consistently throughout.

\begin{theorem}\label{section}
Suppose $(Y,\mathbf f)$ is locally soluble and $\dim Y\ge1$.
Either convention for the real place is allowed.
There is a smooth geometrically integral curve $D\subset Y$ over $\Q$,
locally closed in $Y$, such that $(D,\mathbf f|_D)$ is locally soluble
and restriction induces a bijection
\[
             \Hom_{\Q}(Y,T)\longrightarrow\Hom_{\Q}(D,T)
\]
for every torsor $T$ under every elliptic curve over $\Q$.
If a dominant morphism from $Y$ to a curve is given, its restriction
to $D$ can be required to be dominant.
\end{theorem}

We apply the theorem to products. A curve replacing such a product
can have arbitrarily large genus. The kernel of the map from its Jacobian to
the Albanese variety of the product can be chosen simple over $\Q$ of
dimension at least two, so it contributes no new elliptic quotient. This gives both the field of transcendence
degree one and a terminating algorithm for the finite set of membership
questions attached to each smooth stratum. The algorithm does not require
effective bounds for the specializations in Hilbert irreducibility.

\subsection{Relation to previous work}
For subrings of $\Q$, Eisentr\"ager, Miller, Park and Shlapentokh
\cite{EMPS} realize computably enumerable Turing degrees above the
degree of $\htp(\Q)$. Miller \cite{Miller} studies completeness under
one-reductions relative to presentations by sets of primes.
A different aspect of prescribing residue fields occurs in the study of
polynomial Dedekind domains by Peruginelli \cite{Per}.
Our rings have no rational prime inverted and allow transcendental
elements in the fraction field. The Diophantine input remains over $\Z$.

Two recent preprints treat closely related bounded-degree problems.
Zhu \cite[Theorem~6.7]{Zhu} constructs localizations of number rings
supporting a universal cubic and prescribes two ordered degrees for
quadratic equations of different ranks. Ganz \cite[Theorem~A]{Ganz}
encodes computably enumerable sets by smooth plane quartics over
rings of algebraic integers, with finiteness of the sets of witnesses.
Our assertion \eqref{indep} concerns the full decision problems for
both classes of smooth plane curves on one ring. Here the fraction
field has no new algebraic constants and a soluble smooth curve has a
Zariski dense set of witnesses. The distinction follows from the point
criterion in Theorem~\ref{criterion}.

The starting point is the construction in \cite[Sec.~7]{Yan}, which realizes
Turing degrees for cubics by adjoining function fields of products.
We retain the use of Poonen's plane cubics \cite{Poo}, the divisibility
test for torsor classes, and the analysis of singular cubic hypersurfaces.
We give the arguments needed here. To separate the degrees we bring
in a second family, of Lind--Reichardt type \cite{Lind,Reichardt}.
The key point is that a class killed by three is divisible by four and
a class killed by two is divisible by $27$. Combining this observation
with Theorem~\ref{section} gives an effective criterion for smooth
geometrically integral varieties. We also work with the entire sequence of positive
integer parameters of Poonen's family. Section~\ref{genericsec} studies
generic decision for that sequence. Section~\ref{maxsec} compares
uniform decision across rings with integral points over $\Z$.

The results do not decide $\cT(\Z)$. The undecidability theorem for
unrestricted Diophantine equations over $\Z$ \cite{DPR,Mat} does not
settle that restricted problem. For recent work on the size of integral
solutions of ternary cubics see \cite{Gre}.

\section{Local points and sections by curves}\label{curvesec}

\subsection{Two local facts}
The set $\mathcal L_p(Y,\mathbf f)$ is open in the $p$-adic topology.
On a smooth geometrically integral variety with a $\Qp$-point, every
nonempty $p$-adic open set is Zariski dense. This follows from local
analytic coordinates at a smooth point, including the immediate
zero-dimensional case. Consequently, passing to a nonempty Zariski open
of $Y$ preserves local solubility. The same observation applies to a
finite list of additional open conditions. At the real place the same
density statement follows from real analytic coordinates.

\begin{lemma}\label{local}
Local solubility of $(Y,\mathbf f)$ is decidable from equations for the
variety and the functions. One can compute a bound beyond which every
prime satisfies the local condition.
\end{lemma}
\begin{proof}
In dimension zero the variety is $\Spec\Q$, so only denominators matter.
Otherwise use an affine open and a separating transcendence basis to
identify a smaller nonempty open with an open of an absolutely irreducible
affine hypersurface. The maps, their inverse identities and the expressions
for the $f$ can be found by elimination, or by enumerating rational maps
and checking the identities. Shrink to a principal open on which a partial
derivative and all required denominators are nonzero. Clear rational
denominators.

Outside an effective finite set, the hypersurface remains absolutely
irreducible and its chosen open is nonempty. For example, for each pair
of possible factor degrees use coefficient equations with one nonzero
coefficient normalized, allowing all choices of this coefficient.
Certificates of inconsistency over $\oQ$ give the excluded primes.
Nonvanishing of the open condition is checked by polynomial division
after fixing a leading term. The effective Lang--Weil estimate
\cite{LW,CM} and the degree bound for the complement give a smooth
$\F_p$-point in this open once $p$ exceeds a computable bound.
Hensel lifting and the inverse map give integral values of all the $f$.
When a real point is required, use quantifier elimination for real
closed fields \cite{Tarski}. At the remaining primes use the decidability of $\Qp$ with its valuation
ring \cite{Mac}. This also permits prescribed equalities of valuations
at a finite list of primes.
\end{proof}

\subsection{Choosing a pencil}
Let $X$ be a smooth projective geometrically integral compactification
of $Y$ over $\Q$, obtained by resolution in characteristic zero
\cite{Hir}. Suppose $\dim X=d\ge2$. Fix a projective embedding and cut
by hypersurfaces of sufficiently high degree $e$. We need a pencil in
which \emph{every} geometric member is integral. This condition controls
the reductions of a rational parameter at primes outside a fixed finite set.

\begin{lemma}\label{pencil}
For all sufficiently large $e$ there is a pencil over $\Q$ of the above
degree with the following properties.
\begin{enumerate}
\item All geometric members are integral divisors meeting $Y$.
The general member is smooth. When $d=2$ the pencil may be taken
to be a Lefschetz pencil.
\item Outside a finite set $S$ of primes, for every $a\in\PP^1(\Qp)$
the member $X_a$ has a smooth point in $\mathcal L_p(Y,\mathbf f)$.
\item For each $p\in S$, if $\mathcal L_p(Y,\mathbf f)$ is nonempty, there is a
nonempty $p$-adic open set of parameters with the same property.
\end{enumerate}
\end{lemma}
\begin{proof}
By Benoist's bound \cite[Th\'eor\`eme 0.5]{Ben}, the locus of hypersurfaces
not cutting a geometrically integral divisor has codimension at least two
for $e$ large. The depth hypothesis there holds since $X$ is smooth.
An integral divisor contained in $X\setminus Y$ would equal one of its
finitely many divisorial components, which is impossible for large $e$
by degree. A general line in the parameter space avoids the bad locus.
For a surface intersect this open condition with the open condition of
being a Lefschetz pencil in the Veronese embedding \cite{Del}.
The resulting choices contain rational points, since the Grassmannian
has a dense rational affine chart.

On the incidence variety over $\PP^1$ take the relative smooth locus
lying over $Y$. All geometric fibres are nonempty and geometrically
integral of dimension $d-1$. Spread out the family, its smoothness and
the regular functions over $\Z[1/N]$. Nonemptiness and geometric
integrality of fibres are constructible conditions for this family
of finite presentation \cite{EGA}. The image in $\Spec\Z[1/N]$ of the
bad parameter locus is constructible and misses the generic point,
so it is finite. After excluding these primes the Lang--Weil bound
is uniform in the parameter. Indeed the family has finitely many
affine charts with a fixed bound on the number and degrees of equations
and inequations. Each fibre has a nonempty such chart of dimension
$d-1\ge1$. Enlarge $S$ to ensure an $\F_p$-point in every rational
residue fibre. Properness of $\PP^1$ gives an integral parameter for
$a\in\PP^1(\Qp)$. Pulling the family back to this section and using
smooth lifting proves (2).

For (3) choose a point of $\mathcal L_p(Y,\mathbf f)$ off the base locus where
the map to the pencil is smooth. Such points exist by density and generic
smoothness. The $p$-adic implicit function theorem gives the asserted
open set of parameters. If $Y$ has real points, the real implicit
function theorem gives the analogous nonempty open in $\PP^1(\mathbb R)$.
\end{proof}

\subsection{The last section}
For a smooth projective $X$ let $\Alb(X)$ denote its Albanese variety.
No rational point on $X$ is assumed. We use both the universal property
over $\oQ$ with a geometric base point and the induced homomorphisms
between Albanese varieties over $\Q$ \cite{Milne}.

\begin{lemma}\label{newkernel}
Let $X$ be a surface in Lemma~\ref{pencil}. After taking $e$ sufficiently
large, one can choose a rational parameter such that the member $C$
is smooth, meets the prescribed local conditions, and the map
\[
              \Jac(C)\longrightarrow\Alb(X)
\]
is surjective with connected kernel simple over $\Q$ of dimension at
least two. Here $(Y,\mathbf f)$ is assumed locally soluble.
\end{lemma}
\begin{proof}
For every smooth member the integral Lefschetz hyperplane theorem gives
a surjection $H_1(C(\C),\Z)\to H_1(X(\C),\Z)$. The lattice of $\Alb(X)$
is the latter group modulo torsion. Surjectivity on lattices gives
surjectivity of the homomorphism with connected kernel.
If $H$ is the hyperplane class of the initial embedding, adjunction gives
\[
  2g(C)-2=e^2 H^2+e H\cdot K_X .
\]
Choose $e$ so that $g(C)-\dim\Alb(X)\ge2$. Over the open parameter curve
$U$ of smooth fibres the kernels form an abelian scheme $B\to U$.
The map of relative Jacobians is obtained by functoriality, or by
dualizing restriction on the connected Picard schemes.

Fix a complex fibre. The rational homology of $B$ is the kernel of
$H_1(C,\Q)\to H_1(X,\Q)$, the space of vanishing cycles. The intersection
pairing on it is nondegenerate. Indeed its orthogonal complement
corresponds under duality to the image of $H^1(X,\Q)$, on which
nondegeneracy is hard Lefschetz for the ample class $[C]$.
Picard--Lefschetz theory \cite[Corollaire 5.5]{Del} therefore gives
absolute irreducibility of the topological monodromy on $H_1(B,\Q)$.

Here it suffices to retain a single finite quotient of this monodromy.
Let $b$ be the rank of the integral homology of the kernel. By Burnside's
theorem the complex span of the monodromy matrices is the full matrix
algebra. Choose $b^2$ matrices linearly independent over $\C$.
Their determinant as vectors in $\Z^{b^2}$ is nonzero, so reduction
modulo any prime $\ell$ not dividing it still spans the full matrix
algebra. The action on $B[\ell]$ is thus geometrically absolutely
irreducible, by the complex uniformization of abelian varieties and
comparison for finite \'etale covers.

Take the connected finite Galois cover of $U$ given by the kernel of the
\emph{arithmetic} action on $B[\ell]$. Hilbert irreducibility with weak
approximation \cite[Chap.~3]{Serre} gives a rational parameter with
connected fibre of this cover, lying in the finitely many opens of
Lemma~\ref{pencil}(3) and in the real open when requested.
Its specialization has the full finite image,
since a subgroup acts transitively in the regular action only if it
is the whole group. In particular the specialized $\ell$-torsion is
irreducible over $\F_\ell$ as a Galois module. A nonzero proper abelian
subvariety over $\Q$ would supply a nonzero proper submodule. This
proves simplicity over $\Q$. Local solubility follows from both local
assertions of Lemma~\ref{pencil}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{section}]
In dimension one take $D=Y$. In higher dimension cut successively by
the pencils above. While the ambient dimension is at least three, choose
a smooth member over $\Q$ by weak approximation and Lemma~\ref{pencil}.
The induced homomorphism of Albanese varieties is an isomorphism by
integral weak Lefschetz on $H_1$. Replace the open by its intersection
with the member. For the last cut use Lemma~\ref{newkernel}. If dominance
over a curve is required, first resolve the map to its smooth projective
completion, preserving the open where it is a morphism. Each ample
member dominates that curve, since it meets a general positive-dimensional
projective fibre. Its nonempty open in $Y$ remains dominant.

Let $\bar D$ be the final projective curve and let $E$ act on $T$.
Weil's extension theorem for maps into abelian varieties
\cite{Milne}, applied over $\oQ$ and followed by descent, extends rational
maps from a smooth variety to $T$ across their indeterminacy locus.
In particular a map $D\to T$ extends to $\bar D$.
Its linear part $u:\Jac(\bar D)\to E$ is defined over $\Q$.
It vanishes on the kernel in Lemma~\ref{newkernel}, since that kernel is
simple over $\Q$ of dimension greater than one. The connectedness
proved there gives an actual factorization through $\Alb(X)$, with no
denominator. Over $\oQ$ choose a point of $\bar D$ and translate the
resulting map from $X$ to agree at that point. It then agrees on $\bar D$
by the universal property of the Jacobian. Surjectivity on Albanese
varieties implies uniqueness, so the extension descends to $\Q$.
Restriction to $Y$ gives the assertion.
\end{proof}

\begin{remark}\label{arbdim}
The same proof works simultaneously for torsors under all abelian
varieties over $\Q$ of dimension at most a prescribed $h$. Choose
$g(C)-\dim\Alb(X)>h$ in the final cut. No choice of a finite list of
target varieties is needed.
\end{remark}

\section{Genus-one curves of periods three and two}\label{poonensec}

Write $\GG=\Gal(\oQ/\Q)$ and use continuous Galois cohomology.
For a torsor $T$ under an abelian variety $E$ over $\Q$, its class
$[T]\in H^1(\Q,E)$ is represented by $\sigma\mapsto\sigma O-O$
for any $O\in T(\oQ)$. A smooth projective genus-one curve is viewed
as a torsor under its Jacobian. Its period is the order of this class.
For an elliptic curve $E/\Q$ define
\[
 W(E)=\Ker\left(H^1(\Q,E)\longrightarrow
                       \prod_{p<\infty}H^1(\Qp,E)\right).
\]
The omission of the real place will allow us to use the same convention
for torsors coming from varieties without real points. We shall use $n=27$ and $n=4$.

\subsection{A finite divisibility test}
\begin{lemma}\label{division}
Given $n\ge2$, an elliptic curve $E/\Q$ and a continuous cocycle $d$ representing
a class in $W(E)$, one can decide whether $[d]\in nW(E)$.
The input cocycle is specified by a finite table over a number field.
\end{lemma}
\begin{proof}
Take a finite Galois extension $M/\Q$ through which $d$ factors,
containing $E[n]$ and every $n$-division point of each of its values.
If $n[b]=[d]$, one may arrange $nb_\sigma=d_\sigma$ for every $\sigma$
by subtracting a coboundary. Indeed the point defining the discrepancy
can be divided by $n$ over $\oQ$. Thus each $b_\sigma$ belongs to a
specified set of $n^2$ points of $E(M)$. The homomorphism
\[
          \GG\longrightarrow E(M)\rtimes\Gal(M/\Q),\qquad
          \sigma\longmapsto(b_\sigma,\sigma|_M)
\]
has image of order at most $n^2[M:\Q]$. Its kernel fixes a finite Galois
extension $L$ containing $M$.

If $[b]\in W(E)$, then $L$ is unramified outside primes dividing $n$,
ramified in $M$, or of bad reduction for $E$. At any other prime write
$b_\sigma=\sigma P-P$ on the decomposition group. Inertia fixes $nP$,
since $d$ is zero on inertia. Over the maximal unramified local extension,
$nP$ extends to an integral section by properness of the good model.
Multiplication by $n$ is finite \'etale there, so inertia fixes every
lift, in particular $P$. This proves the ramification assertion.

These conditions give an effective discriminant bound. For instance,
for a local extension of ramification index $e$ the exponent of the
different is at most $e-1+e v_p(e)$ \cite{Local}. Effective
Hermite--Minkowski finiteness now gives a finite list of fields \cite{Cohen}.
For each one enumerate tables on $\Gal(L/\Q)$ with the prescribed values
of $nb_\sigma$, and check the cocycle equations. To test local triviality
of a surviving table, descend $E_L$ by the twisted action
$P\mapsto b_\sigma+\sigma P$. Explicit projective equations result by
summing twisted conjugates of a very ample divisor, taking an invariant
basis of sections by Galois descent, and computing the relations.
All these operations are linear algebra and divisor arithmetic on a
curve over a number field. The descended curve has a $\Qp$-point exactly
when the cocycle is trivial locally. Apply Lemma~\ref{local} with no
functions, omitting the real condition throughout this test. The enumeration is exhaustive by the bounds above.
\end{proof}

\subsection{The plane cubics}
For $t\in\Z_{>0}$ put $a_t=t^2+82$, $b_t=t^2+22$, and $u_t=a_t/b_t$.
Use the family in the published version of \cite[Sects.~4--5]{Poo},
\begin{equation}\label{family}
 C_t:\quad 5X^3+9Y^3+10Z^3+12u_t^3(X+Y+Z)^3=0 ,
 \qquad E_t=\Jac(C_t).
\end{equation}
These curves are smooth, everywhere locally soluble, and have no
rational point. The function $t\mapsto j(E_t)$ is a nonconstant rational
function over $\Q$. We use its computability, which also follows from
the formulas in \cite{Poo,Fisher}. The ternary polynomial in
Theorem~\ref{main} is
\begin{equation}\label{familyG}
 G_t=b_t^3\big(5(x+z)^3+9y^3+10\big)+12a_t^3(x+z+y+1)^3 .
\end{equation}
Its zero set is isomorphic to $(C_t\cap\{Z\ne0\})\times\A^1$.

\begin{lemma}\label{affine}
For every positive integer $t$ the chart $Z=1$ in \eqref{family}
has a point with both coordinates in $\Zp$ for every $p$.
\end{lemma}
\begin{proof}
Use the pencil in $\PP^3$ given by
\[
 V:\ 5X^3+9Y^3+10Z^3+12W^3=0,\qquad
                  b_t W=a_t(X+Y+Z).
\]
For $p\notin\{2,3,5,359\}$ every geometric residue member of this
pencil is a smooth cubic or an integral nodal cubic
\cite[Sec.~4]{Poo}. Use primitive local coordinates for the pencil
parameter, including when $p\mid b_t$. A smooth cubic has at least
$p+1-2\sqrt p$ rational points, and a nodal cubic has at least $p-1$
smooth ones by normalization. For $p\ge11$ either number is greater
than three. The hyperplane $Z=0$ cuts out at most three geometric points
on the member, so a smooth point with $Z\ne0$ lifts. Scaling $Z$ to one
gives the assertion even when $u_t$ is not integral.

For $p=2,3,5$ one has $u_t\in1+p\Zp$. Write
$h_u(X,Y)=5X^3+9Y^3+10+12u^3(X+Y+1)^3$.
At $2$ and $5$ use respectively $(1,1)$ and $(2,-2)$ modulo $p$,
with $h_{u,X}$ a unit. At $3$ the polynomial
$h_{u_t}(1+3s,2)/9$ has integral coefficients and reduces to a linear
polynomial with nonzero slope, since $u_t^3\equiv1\bmod 9$ and
$h_{u_t,X}(1,2)/3\equiv2\bmod3$.

At $7$ and $359$, $b_t$ is always a unit. For completeness the table
counts residue parameters by the least $X\in\{0,\ldots,5\}$ at which
a smooth affine point occurs. The following finite computation reproduces
all entries.
\[
\begin{array}{c|rrrrrr}
p\backslash X &0&1&2&3&4&5\\\hline
7&5&0&0&2&0&0\\
359&245&74&20&10&6&4
\end{array}
\]
For each $t=0,\ldots,p-1$, compute $u=a_t b_t^{p-2}\bmod p$.
For $X=0,\ldots,5$ in increasing order, run through $0\le Y<p$
and put $q=36u^3(X+Y+1)^2$. Count $t$ once, at the first $X$ for
which some $Y$ satisfies
\[
 h_u(X,Y)=0,\qquad (15X^2+q,27Y^2+q)\ne(0,0)
 \quad\text{in }\F_p .
\]
The row sums are $p$, so Hensel lifting finishes the proof.
\end{proof}

\begin{proposition}\label{nondiv}
For every $t\in\Z_{>0}$ one has $[C_t]\notin 27W(E_t)$.
\end{proposition}
\begin{proof}
Write $C=C_t$ and $E=E_t$. A hyperplane section gives $3[C]=0$.
If $[C]=27\xi$ with $\xi\in W(E)$, the class $\eta=2\xi$ is locally
trivial also at the real place, by restriction and corestriction over
$\C/\mathbb R$. Moreover $54\eta=4[C]=[C]$. For a torsor $T$ of
class $\eta$ this supplies a morphism $f:T\to C$ with linear part $[54]$,
by pushing out the torsor. We show that every Brauer class on $V$
pulls back to a constant on $T$ along $T\to C\hookrightarrow V$.

Indeed adjoining $\zeta_3$ and the cube roots of $9/5,10/5,12/5$
splits all the lines on $V$ over a Galois extension of degree dividing
$54$. The geometric Picard group is free and generated by line classes,
and $\Br(\bar V)=0$, since $\bar V$ is a smooth rational cubic surface
\cite{Manin}. Inflation--restriction and the norm therefore show
that $54$ kills $H^1(\Q,\Pic\bar V)$. By the degree sequence for $C$,
\[
                 H^1(\Q,\Pic\bar C)=H^1(\Q,E)/\langle[C]\rangle .
\]
Thus the image of a class from $H^1(\Q,\Pic\bar V)$ is represented
by some $\beta$ with $54\beta\in\langle[C]\rangle$.
On the degree-zero Picard groups $f^*$ acts by $[54]$. Its image on
this cohomology class is consequently zero modulo $\langle\eta\rangle$.
The low-degree Hochschild--Serre sequence and functoriality give the
claim about Brauer classes \cite{Sko}.

An adelic point of $T$ would now give an adelic point of $V$ orthogonal
to $\Br(V)$ by global reciprocity. This contradicts the Brauer--Manin
obstruction on the Cassels--Guy surface $V$ recalled in
\cite[Sec.~5]{Poo}. Such an adelic point exists by the local triviality of
$\eta$, completing the contradiction.
\end{proof}

\subsection{Isogeny classes of the parameters}
Put $s\sim t$ if $E_s$ and $E_t$ are isogenous over $\Q$.
Number the classes from zero by increasing least positive representative.
Write $\lambda(t)$ for the index of the class of $t$ and $r_i$ for the least
representative of class $i$.

\begin{lemma}\label{class}
The functions $\lambda$ and $i\mapsto r_i$ are computable. Each class
has at most $M=8\deg(j)$ parameters, where $j(t)=j(E_t)$ is taken in
lowest terms as a map of projective lines. In particular
\[
                         i+1\le r_i\le Mi+1 .
\]
\end{lemma}
\begin{proof}
Kenku's theorem \cite{Ken} gives at most eight $\Q$-isomorphism classes
per $\Q$-isogeny class. Each $j$-value has at most $\deg(j)$ preimages.
There are thus infinitely many classes. To decide isogeny enumerate
isogenies over $\Q$ and simultaneously search for a common good prime
at which the Frobenius traces differ. If the latter search fails, the
curves are isogenous by Faltings' theorem \cite{Fal}. Scanning positive
integers in order computes the two functions and gives the bounds.
\end{proof}

\subsection{Quartics of Lind--Reichardt type}
List in increasing order the primes $p_i$ in the following set
$\Pi$. For a prime $p$ its defining conditions are
\begin{equation}\label{primes}
\begin{gathered}
 p\equiv1\pmod{16},\qquad 2^{(p-1)/4}\equiv-1\pmod p,\\
 p\not\equiv1\pmod5,\qquad p\not\equiv4\pmod{13},\qquad
                                      p\not\equiv10\pmod{17}.
\end{gathered}
\end{equation}
The first line makes $2$ a square but not a fourth power modulo $p$.
The second line will give simple affine points of a smooth quartic at
small primes. The sequence is computable and starts with $p_0=97$.
Indeed $2^{24}\equiv-1\bmod97$, and $17$ fails the condition at $13$.

\begin{lemma}\label{densityprime}
The relative natural density of $\Pi$ in the primes is
$165/4096$.
\end{lemma}
\begin{proof}
The field $F=\Q(\zeta_{16},\sqrt[4]{2})$ has degree $16$ over $\Q$.
The cyclotomic subfield contains $\sqrt2$ but cannot contain
$\sqrt[4]{2}$ since $\Q(\sqrt[4]{2})/\Q$ is not Galois.
The first line of \eqref{primes} prescribes the unique nonidentity
element of $\Gal(F/\Q(\zeta_{16}))$ as Frobenius. This element is
central, since its order-two subgroup is normal. The field $F$ is
ramified at no odd prime, and $\Q(\zeta_{5\cdot13\cdot17})$ is
unramified at two. Their intersection is therefore unramified at all
finite primes and equals $\Q$ by Minkowski's discriminant bound.
Chebotarev in the compositum \cite{Neu} now gives the density
\[
                 \frac1{16}\cdot\frac34\cdot\frac{11}{12}
                              \cdot\frac{15}{16}=\frac{165}{4096}.
                 \qedhere
\]
\end{proof}

For $p=p_i$ let $L_p$ denote the smooth projective model of
\begin{equation}\label{quartic}
                           x^4-2y^2=p .
\end{equation}
The equation with $p=17$ is the classical Lind--Reichardt example
\cite{Lind,Reichardt}. We give the local and cohomological details that
allow the whole sequence to be used with a fixed divisibility test.

\begin{proposition}\label{lind}
The affine equation \eqref{quartic} has a real point and a point in
$\Z_q^2$ at every prime $q$. Its Jacobian is
\[
                              J_p:\ v^2=u^3+pu .
\]
These Jacobians are pairwise nonisogenous over $\Q$. The class $[L_p]$
has order two and does not belong to $4W(J_p)$.
\end{proposition}
\begin{proof}
Real solubility is immediate. Since $p\equiv1\bmod16$, it is a fourth
power in $\Z_2^\times$. For example substitute $x=1+4s$ into
$(x^4-p)/16$ and apply Hensel's lemma to the resulting polynomial,
which has unit linear coefficient and all higher coefficients even.
At $q=p$ take $x=1$ and lift a square root of $(1-p)/2$, using
$(2/p)=1$. At all other odd primes the double cover of the line has
good reduction, since its four branch points stay distinct. For
$q\ge7$ the Hasse bound gives more than two points, at most two of
which lie over infinity. For $q=3,5$ there is no rational point at
infinity since $2$ is a nonsquare, and the Hasse bound is positive.
In each case an affine point lifts.

The double cover has genus one and gives $2[L_p]=0$. Over
$\Q(\sqrt2)$ an isomorphism with $J_p$ is given birationally by
\[
                       u=x^2+\sqrt2\,y,\qquad v=\sqrt2\,xu .
\]
The inverse recovers $x=v/(\sqrt2\,u)$ and then $y$. Conjugation
changes $(u,v)$ to $(p/u,-pv/u^2)$, translation by $(0,0)$ on $J_p$.
Translations act trivially on the Jacobian, proving the identification
over $\Q$. The discriminant $-64p^3$ has valuation three at $p$,
so this model is minimal there and has bad reduction. All the other
curves in the list have good reduction at $p$. The good reduction
criterion \cite{ST} precludes a rational isogeny.

Consider the quaternion algebra $\mathcal A=(p,y)$ on the function
field of $L_p$. It extends to $\Br(L_p)$ by the residue criterion
\cite{Sko}. The poles of $y$ have order two, and at a zero its
residue field contains a square root of $p$ since $x^4=p$.
We compute the local invariants on the affine open $y\ne0$.
These determine the evaluations everywhere by continuity and density.

At the real place and at $2$ the first entry is a square. For odd
$q\ne p$ with $p$ nonsquare in $\Q_q$, the quadratic extension is
unramified. If $v_q(x)<0$ then $v_q(y)=2v_q(x)$, and if $x$ is integral,
$y$ is a unit because $x^4\equiv p\bmod q$ is impossible. Thus the
second entry is a norm and the invariant is zero. The split case
also has invariant zero. At $p$ a positive valuation of $x$ is
impossible since $x^4-p$ would have odd valuation. Hence $w=y/x^2$
is a unit satisfying
\[
                               2w^2\equiv1\pmod p .
\]
It is a nonsquare modulo $p$ by \eqref{primes}. The Hilbert symbol
$(p,w)_p$ is $-1$, so the invariant of $\mathcal A$ is $1/2$ at $p$.
This proves a Brauer--Manin obstruction, in particular $[L_p]\ne0$.

If $[L_p]=4\xi$ with $\xi\in W(J_p)$, the torsor $T$ of class
$\eta=2\xi$ would have points at all places, including the real one.
There would be a map $T\to L_p$ of linear part $[2]$.
As in Proposition~\ref{nondiv}, represent the image of $\mathcal A$
in $H^1(\Q,\Pic\bar L_p)$ by $\beta\in H^1(\Q,J_p)$ modulo
$\langle[L_p]\rangle$. Since $\mathcal A$ is killed by two,
$2\beta\in\langle[L_p]\rangle\subseteq\langle\eta\rangle$.
The pullback to $T$ is consequently constant, contradicting the
sum of local invariants just computed.
\end{proof}

\subsection{Smooth plane quartics}
The naive plane closure of \eqref{quartic} is singular. We also need
the following smooth double cover of its normalization,
\begin{equation}\label{smooth4}
        Q_i:\quad X^4-2(Y^2+8Z^2)^2=p_iZ^4 .
\end{equation}
The map on $Z=1$ is $(x,y)\mapsto(x,y^2+8)$ and extends to
$Q_i\to L_{p_i}$ by properness.

\begin{lemma}\label{quartlocal}
The curve $Q_i$ is a smooth plane quartic over $\Q$ with four distinct
geometric points at infinity. Its chart $Z=1$ has a real point and
a $\Z_q$-point for every prime $q$.
\end{lemma}
\begin{proof}
Put $p=p_i$. At infinity $X^4=2Y^4$ gives four distinct points
in every odd characteristic, all smooth. On the affine chart in
characteristic different from two, simultaneous vanishing of the two
derivatives requires $x=0$ and either $y=0$ or $y^2=-8$. These give
singularities only if $p+128=0$ or $p=0$, respectively. This proves
smoothness in characteristic zero and away from $2p(p+128)$.

At $y=0$ we need $x^4=p+128$. This is possible over $\mathbb R$ and
$\Z_2$. For odd $q\le47$ compute the set $U_q$ of nonzero
residues attained by $x^4-2(y^2+8)^2$ at points where its gradient
is nonzero. The complete list of exceptions is
\[
\begin{array}{c|cccc}
 q &5&13&17&\text{other odd primes up to }47\\\hline
 \F_q^\times\setminus U_q &\{1\}&\{4\}&\{10\}&\varnothing .
\end{array}
\]
To check the table, initialize $S=\{1,\ldots,q-1\}$.
For each $0\le y<q$ put $b=y^2+8\bmod q$. For each $0\le x<q$
such that $x\ne0$ or $yb\ne0\bmod q$, remove $x^4-2b^2\bmod q$
from $S$ if present. The final sets $S$ are the entries shown.
Since $p\ge97$, the second line of \eqref{primes} gives a smooth
affine zero for every one of these $q$.

Suppose $q\ge53$. At a prime of smooth reduction the
Hasse--Weil bound gives at least $q+1-6\sqrt q>8$ rational points,
enough to avoid infinity. At $q=p$, fix $s^2=2$ in $\F_p$. The
reduction is the union of the two smooth conics
$X^2=\pm s(Y^2+8Z^2)$. Each has $p+1$ points. Removing their intersections
and the points at infinity leaves a smooth affine point.

It remains to consider $q\mid p+128$. The affine reduction
\[
                         x^4=2y^2(y^2+16)
\]
is geometrically integral by Eisenstein at a simple root of $y^2+16$
over $\overline{\F}_q$. The normalization has genus at most three.
The map given by $y$ has degree four, so at most eight geometric
points lie over $0$ and $\infty$ together. All other points map to
the smooth affine locus. The same Hasse--Weil bound supplies a rational
point there. In each case a smooth point lifts to $\Z_q$.
\end{proof}

\begin{lemma}\label{threefactors}
For $p=p_i$ the Jacobian of $Q_i$ is isogenous over $\Q$ to the
product of the three elliptic curves
\begin{align*}
 J_p &: v^2=u^3+pu,\\
 E'_p &: v^2=u(u^2-64u-8p),\\
 E''_p &: v^2=u^3+8p(p+128)u .
\end{align*}
Each factor has bad reduction at $p$. In particular $\Jac(Q_i)$
has no elliptic quotient over $\Q$ with good reduction at $p$.
\end{lemma}
\begin{proof}
The three coordinate sign changes generate a group of order four in
projective space. On $Z=1$ the quotient by the sign of $Y$ is $L_p$.
The quotient by the sign of $X$ is
$w^2=2y^4+32y^2+p+128$. For the sign of $Z$ work on $Y=1$ and put
$t=X/Y$ and $z=Z/Y$. Completing the square in $z^2$ gives
\[
           w^2=(p+128)t^4-2p,\qquad w=(p+128)z^2+16 .
\]
Each quotient has genus one. The full quotient is the conic obtained
by taking the squares of all three homogeneous coordinates, so has
genus zero. On the space of differentials the invariant line for each
involution is fixed by that involution and negated by the other two.
The three distinct characters give a direct sum. The induced map from
the Jacobian to the product of the three quotient Jacobians is therefore
an isogeny, as its pullback on differentials is an isomorphism.

For a separable quartic $w^2=a t^4+b t^2+c$ with $a\ne0$, its
Jacobian is $v^2=u(u^2-2bu+b^2-4ac)$. Indeed, putting $s^2=a$ gives
a birational isomorphism by
\[
                    u=2at^2+2sw+b,\qquad v=2stu .
\]
Changing the sign of $s$ amounts to translation by $(0,0)$, which
proves descent on the Jacobian. Applying the formula gives the last
two displayed factors. At $p$ the valuations of their discriminants
are two and three, respectively. For the middle curve use
$16(-8p)^2(4096+32p)$, and for the last use
$-64(8p(p+128))^3$. The first curve has valuation three as well.
All valuations are positive and less than twelve, so the integral
models are minimal and the reduction is bad. Any elliptic quotient
is isogenous to at least one factor. Good reduction is invariant under
isogeny, proving the assertion.
\end{proof}

\section{A computable finite set attached to a variety}\label{bsec}

Let $Y$ be smooth and geometrically integral over $\Q$ with
$Y(\Qp)\ne\varnothing$ for all $p$. Use the following list of triples $(k,E,n)$, in
which a given index $k$ may have several representatives,
\begin{equation}\label{triples}
 (2\lambda(t),E_t,27)\quad(t\ge1),\qquad
 (2i+1,J_{p_i},4)\quad(i\ge0).
\end{equation}
Define
\begin{equation}\label{Bdef}
 \cB(Y)=
 \left\{k:
 \begin{array}{l}
  \text{for some } (k,E,n)\text{ in \eqref{triples} there is an } E
     \text{-torsor }T\\
  \text{with a }\Q\text{-map }Y\to T\text{ and }[T]\notin n W(E)
 \end{array}\right\}.
\end{equation}
Every such torsor is locally trivial at the finite places.
By extension of maps to torsors, $\cB$ is unchanged on nonempty
opens and on smooth projective compactifications. A rational map
$Z\hto Y$ implies $\cB(Y)\subseteq\cB(Z)$ whenever both sets are
defined. One composes on the domain of the rational map and then
extends. Dominance is unnecessary.

\begin{lemma}\label{prod}
One has
\begin{align*}
   \cB(Y\times Z)&=\cB(Y)\cup\cB(Z), & \cB(\A^1)&=\varnothing,\\
   \cB(C_t)&=\{2\lambda(t)\}, & \cB(L_{p_i})&=\{2i+1\}.
\end{align*}
\end{lemma}
\begin{proof}
Pass to smooth projective models. For a geometric point $P$ of $Y$
let $\alpha_Y$ be the class of the Albanese torsor, represented by
$\sigma\mapsto[\sigma P-P]$ in $\Alb(Y)$, where brackets denote the
Albanese image of a degree-zero cycle. The possible classes of
$E$-torsors receiving a map from $Y$ are precisely the images of
\begin{equation}\label{push}
 \Hom_\Q(\Alb(Y),E)\longrightarrow W(E),\qquad
                      u\longmapsto u_*\alpha_Y .
\end{equation}
One direction follows by taking the linear part of the map.
For the other, push out the Albanese torsor and its universal map.
All these classes are locally trivial at finite primes because $Y$ has
the indicated points.

The Albanese variety of a product is the product of the Albanese
varieties, by the rigidity lemma. Using a pair of base points gives
the pair of cocycles. The class in \eqref{push} for the product is
therefore a sum of classes obtained from its factors. If the sum lies
outside $nW(E)$, at least one summand does. The projections give the
reverse inclusion. Finally $\Alb(\PP^1)=0$.

For any smooth plane cubic $C$ with points at the finite places,
all classes in \eqref{push} are killed by three. Each such class $\xi$
satisfies $\xi=4\xi$, so no odd index contributes to $\cB(C)$.
Any even index that occurs must come from the isogeny class of
$\Jac(C)$, since a nonzero homomorphism of elliptic curves is an isogeny.
Thus there is at most one such index. For $C_t$ the identity map and
Proposition~\ref{nondiv} give $2\lambda(t)$. For $L_{p_i}$ the same
argument uses $2\xi=0$, hence $\xi=27\xi$, excluding all even indices.
Proposition~\ref{lind} gives the required odd index and excludes all
other odd indices by nonisogeny. No disjointness between the two lists
of isogeny classes is needed.
\end{proof}

\begin{proposition}\label{smoothlabels}
Let $C$ be a smooth projective curve with points at all finite places
and a rational divisor of degree $d>0$.
If $3\nmid d$, $\cB(C)$ has no even indices. If $2\nmid d$, it has no
odd indices. The number of indices of each parity is at most $g(C)$.
In particular
\[
                         \cB(Q_i)=\{2i+1\}.
\]
\end{proposition}
\begin{proof}
The Albanese torsor of $C$ is $\Pic^1(C)$, so $d\alpha_C=0$ because
$\Pic^d(C)$ has a rational point. In \eqref{push} any image class
$\xi$ is therefore a multiple of $n$ in $W(E)$ if $\gcd(n,d)=1$.
Indeed $an+bd=1$ gives $\xi=n(a\xi)$. Within either parity distinct
indices require pairwise nonisogenous elliptic quotients of $\Jac(C)$.
By Poincar\'e complete reducibility their number is at most its dimension.

The hyperplane class on $Q_i$ has degree four, excluding even indices.
The map to $L_{p_i}$ and Lemma~\ref{prod} give the index $2i+1$.
For $j\ne i$, the curve $J_{p_j}$ has good reduction at $p_i$,
so cannot be a quotient of $\Jac(Q_i)$ by Lemma~\ref{threefactors}.
This excludes every other index.
\end{proof}

\subsection{An effective bound on the target curves}
\begin{lemma}\label{targets}
Let $D$ be a smooth projective geometrically integral curve over $\Q$.
One can compute a finite list containing all triples $(k,E,n)$ in
\eqref{triples} with $\Hom_\Q(\Jac(D),E)\ne0$.
\end{lemma}
\begin{proof}
Let $J=\Jac(D)$. Compute a finite set $S$ containing $2$ and all primes
of bad reduction of $D$ by spreading out a smooth projective model
and checking the Jacobian criterion on affine charts. Outside $S$ the
Jacobian has good reduction. If $E$ is an elliptic quotient of $J$, it
too has good reduction outside $S$, by the unramified Tate module
criterion \cite{ST} applied with an auxiliary prime different from the
residue characteristic. For odd indices, Proposition~\ref{lind} leaves
only the primes $p_i\in S$.

We recall the effective argument for elliptic curves with prescribed
good reduction \cite{Kou,Smart}. The field of definition of $E_t[2]$
has degree at most six and is unramified outside $S$. List the finitely
many possible fields by the discriminant argument of
Lemma~\ref{division}. In each field a cross ratio $\mu$ of the branch
points of the double cover of the line satisfies
\[
            j=2^8\frac{(1-\mu+\mu^2)^3}{\mu^2(1-\mu)^2}.
\]
At places outside $S$ the integrality of $j$ forces both $\mu$ and
$1-\mu$ to be units, by considering positive, negative and zero valuations
of $\mu$. The effective $S$-unit equation thus supplies a finite list
of $j$-values. Retain rational ones and solve $j(E_t)=j$ for positive
integers $t$. Nonconstancy makes each list finite.
\end{proof}

\subsection{Computing the image of the Albanese class}
For clarity we give a rank computation that avoids any decision about
the rank of a Mordell--Weil group. We use effective arithmetic of
divisors on curves, including Riemann--Roch spaces and equality
of divisor classes \cite{Hess}.

\begin{lemma}\label{homcomp}
For $D$ as in Lemma~\ref{targets} and $E/\Q$ elliptic, one can compute
homomorphisms spanning $\Hom_\Q(\Jac(D),E)$ modulo any prescribed
prime power $\ell^a$ and cocycles
for their images in \eqref{push}.
\end{lemma}
\begin{proof}
Write $J=\Jac(D)$ and $g=\dim J$. The case $g=0$ is immediate.
Choose an algebraic point $P$ on $D$. Enumerate maps
$f:D_{\oQ}\to E_{\oQ}$ with $f(P)=0$ whose Galois conjugates differ
from $f$ by constant translations. This is effective by enumerating
rational functions over number fields, checking the equation, extending
on the smooth projective curve, and testing constancy of
$f-{}^\sigma f$ in a finite normal closure. These maps correspond
exactly to $u\in H=\Hom_\Q(J,E)$ via $f(Q)=u([Q-P])$.
The table $\sigma\mapsto f(\sigma P)$ represents $u_*\alpha_D$.

For each $k\ge1$ compute the Galois actions on $J[\ell^k]$ and $E[\ell^k]$.
Enumerate degree-zero divisors over number fields, test whether $\ell^k$
times the class vanishes, and retain distinct classes until
$(\ell^k)^{2g}$ have been found for $J$. A normal closure of their
fields of definition suffices. Group operations, bases and Galois
matrices follow from finite computations. One may lift a previously
chosen basis along multiplication by $\ell$. A map $f$ acts on a divisor
$\sum a_Q Q$ of degree zero by $\sum a_Q f(Q)$.

The free abelian group $H$ has finite rank. The map
\[
                H/\ell H\longrightarrow\Hom_{\F_\ell}(J[\ell],E[\ell])
\]
is injective, since a homomorphism
killing $J[\ell]$ factors over $\Q$ through $[\ell]:J\to J$.
The dimension spanned by the enumerated maps on $\ell$-torsion thus
provides increasing lower bounds for $\rk H$, eventually exact.

For upper bounds use the linear equations
\begin{equation}\label{matrixeq}
    \rho_E(\sigma)U-U\rho_J(\sigma)=0
\end{equation}
on the $4g$ entries of a $2$ by $2g$ matrix over $\Q_\ell$, with the
two Galois representations on the respective Tate modules.
At precision $\ell^k$ include equations for every element in the finite
joint Galois image. Any minor of size $b$ nonzero modulo $\ell^k$
gives the upper bound $4g-b$ for the dimension of the simultaneous
kernel over $\Q_\ell$. Indeed each row lifts to a row for an actual Galois
element. The full row space has a basis drawn from finitely many rows.
A nonzero maximal minor for these rows remains nonzero at sufficiently
high precision. The upper bounds therefore converge to the dimension
of the kernel. Faltings' isogeny theorem \cite{Fal} identifies this
dimension with $\rk H$.

Run the bounds in parallel until they agree. Select a basis of the
computed image on $\ell$-torsion. Its lifts span $H/\ell^a H$ by successive
reduction modulo $\ell$. Their cocycles were computed above.
\end{proof}

\begin{proposition}\label{effectiveB}
For every smooth geometrically integral $Y/\Q$ with points at all
finite places, the set $\cB(Y)$ is finite and computable. Given a
locally soluble $(Y,\mathbf f)$ of positive dimension, one can find a
smooth curve mapping to $Y$ satisfying the pulled-back local conditions
and having precisely this set. One may impose the dominance condition
of Theorem~\ref{section}.
\end{proposition}
\begin{proof}
For a curve take its smooth projective completion by normalization.
For each triple in Lemma~\ref{targets}, apply Lemma~\ref{homcomp} modulo $n$
and test the resulting finitely many classes by Lemma~\ref{division}.
The composite of \eqref{push} with passage to $W(E)/nW(E)$
factors through the homomorphisms modulo $n$. Its image is nonzero
if and only if at least one of the tested classes survives.
In dimension zero the set is empty.

For higher dimension enumerate $\cB(Y)$ from below. For each triple
enumerate rational maps $f:Y_{\oQ}\hto E$ whose conjugates differ
from $f$ by translations. If $c_\sigma=f-{}^\sigma f$ is constant for
every $\sigma$, the $c_\sigma$ form a cocycle and $f$ descends to a
map into the associated twist. Conversely every torsor map arises this
way after a geometric trivialization. These are finite tests on rational
functions in a normal closure. Lemma~\ref{division} detects the required
nondivisibility.

In parallel enumerate smooth geometrically integral curves $D$ over
$\Q$ and maps to $Y$. One may use affine opens, tracing all specified
functions, and check nonconstancy of the composite with the specified
curve when required. Keep the locally soluble pairs by Lemma~\ref{local}
and compute $\cB(D)$ in each case. These are finite upper bounds by
functoriality. In computing $\cB(Y)$ alone take the list of functions
empty. By Theorem~\ref{section} at least one upper bound equals
$\cB(Y)$. Stop as soon as every element of some upper bound has appeared
in the lower enumeration. The two inclusions prove correctness and the
existence of an exact upper bound proves termination.
\end{proof}

All enumerations here use polynomial equations over computable number
fields. Absolute components, smooth opens and identities of rational
functions can be computed by factorization, Gr\"obner bases and primary
decomposition \cite{GTZ}. In the last proof the algorithm never needs
to recognize simplicity of the kernel in a particular pencil.

\section{Constructing the Euclidean domain}\label{ringsec}

Fix an enumeration of $A$. We give two constructions. For $R_A\subset K_A$
we require a real point at each stage and in every pair to be adjoined.
For $R_A^{\mathrm f}\subset K_A^{\mathrm f}$ we impose only the finite
conditions. In the proof write $R,K$ for the pair under consideration.
We construct a sequence of smooth
geometrically integral curves $D_s/\Q$, dominant transition maps
$D_{s+1}\to D_s$, and lists of regular functions $\mathbf f_s$.
At each stage require
\begin{equation}\label{inv}
 \mathcal L_p(D_s,\mathbf f_s)\ne\varnothing\quad(p\text{ prime}),\qquad
                  \cB(D_s)\subseteq A .
\end{equation}
In the first construction add $D_s(\mathbb R)\ne\varnothing$ to
\eqref{inv}. Every subsequent list retains the pullbacks of earlier functions.
Begin with $\A^1$ and the empty list. We perform the following two
operations in a fair computable order.

\subsection{Adjoining points}
Enumerate pairs consisting of a smooth geometrically integral curve
$C/\Q$ and a list
$\mathbf g$ satisfying \eqref{inv}. This is a computably enumerable
condition. Compute the local test and $\cB(C)$, then wait for every
member of the finite set to enter $A$. The waits run in parallel.
When processing an enumerated pair, form $D_s\times C$ with the two
pulled-back lists. This product is locally soluble, and its set
\eqref{Bdef} is $\cB(D_s)\cup\cB(C)$ by Lemma~\ref{prod}.
Proposition~\ref{effectiveB} gives a curve mapping to the product with
that same set and the required local conditions, dominant over $D_s$.
Use it for $D_{s+1}$. The two projections retain the old field and
produce a point of $C$ with all specified functions on the new list.

\subsection{Prescribing valuations}
For every stage $s$ enumerate the nonzero elements of $\Q(D_s)$.
Process each in due course on the then current curve $D$. Let $h$ be
its pullback. Shrink to an open where $h$ and $1/h$ are regular.
For every prime outside a computable finite set $S$, Lemma~\ref{local}
applied with both functions added guarantees a point satisfying the old
conditions and $v_p(h)=0$. At each $p\in S$ find an integer $k_p$
realized as $v_p(h)$ at a point satisfying the old conditions on the
open. Search the integers in order of increasing absolute value, using
the local decision procedure. Existence follows by density.
Set
\[
                r=\prod_{p\in S}p^{k_p}\in\Q_{>0}.
\]
Add $h/r$ and $r/h$ to the list on the open. The new list has a
simultaneous local point at each prime, and fixes the value of $h$
there to $v_p(r)$ at every subsequent stage. The operation leaves
$\cB$ unchanged. The two operations can be interleaved by bounded
simulation of the enumerations and servicing their outputs in order.
In particular no step waits for a negative membership decision about $A$.

\begin{proposition}\label{domain}
The direct limit $K=\bigcup_s\Q(D_s)$ has computable normalized
valuations $v_p$ with finite support on each nonzero element. The ring
\[
 R=\{0\}\cup\{h\in K^\times:v_p(h)\ge0\ \text{for every }p\}
\]
and $K$ satisfy the assertions of Theorem~\ref{main}(1), with formal
reality asserted only for the first construction.
\end{proposition}
\begin{proof}
Images of rational functions are computable under the transition maps,
and equality is tested in a common stage. One obtains a computable
presentation by using the least valid code of each element, comparing
only with smaller codes. A pair of a stage number and a rational
expression is a valid code exactly when the denominator is nonzero
there. The field has transcendence degree one since the transitions are
dominant between curves. Geometric integrality puts every element
algebraic over $\Q$ in $\Q$, already at the stage where it appears.

In the first construction $K$ is formally real. An identity expressing
$-1$ as a finite sum of squares would hold on some stage curve. A real
point off the poles exists by density, yielding a contradiction in
$\mathbb R$.

For $h\ne0$ use the finite list of valuations of its assigned $r$,
and put $v_p(0)=+\infty$. Any finite collection of assignments can
be evaluated at one common local point of a later curve, avoiding
further poles and zeros of finitely many nonzero functions. In particular
two assignments to equal elements coincide. Applying the ordinary
$p$-adic identities to $h,k,hk,h+k$ proves multiplicativity and the
ultrametric inequality, with the zero cases immediate. Constants have
their usual valuations. Every retained regular function has nonnegative
values, by evaluating it together with its assignment. Waiting for the
task of a given nonzero element computes its entire finite support and
values. Thus $R$ is computable and clearing finitely many negative
valuations shows $\Frac R=K$.

For $h\in R$ and $j\ge1$ evaluate $h$ and the assignments of the
nonzero differences $h-a$ for $0\le a<p^j$ on a common local point.
The resulting $p$-adic integer has a residue $a$, so $v_p(h-a)\ge j$.
At the other primes $h-a$ remains integral, whence $h-a\in p^jR$.
Distinct ordinary residues remain distinct. The Chinese remainder
theorem yields the claimed natural isomorphisms for all $m$.

Every $h\in R\setminus\{0\}$ is a unit times the positive integer
\[
                          N(h)=\prod_p p^{v_p(h)} .
\]
For $a,b\in R$, $b\ne0$, find the unique integer $0\le c<N(b)$
with $a-c\in N(b)R=bR$ by testing divisibility in the field.
Then $(a-c)/b\in R$, and either $c=0$ or $N(c)=c<N(b)$.
This gives computable Euclidean division. Every nonzero ideal is
principal, and the valuations of a positive integer determine it uniquely.
\end{proof}

In either construction each completion for
$v_p$ is the usual $\Qp$ on the field and $\Zp$ on the ring. Indeed
$R$ embeds in $\varprojlim_j R/p^jR=\Zp$ by separatedness,
and contains the dense subring $\Z$. The maps on the fraction field
are the induced embeddings in $\Qp$.

\begin{theorem}\label{criterion}
Include the real place in local solubility for the first construction.
For every smooth geometrically integral $Y/\Q$ with regular functions
$\mathbf f$ one has
\begin{align}
 &\exists\,y\in Y(K_A)\quad f(y)\in R_A\text{ for all } f\in\mathbf f
 \notag\\[-2pt]
 &\hspace{20mm}\Longleftrightarrow\quad
 (Y,\mathbf f)\text{ is locally soluble and }\cB(Y)\subseteq A .
 \label{criterionEq}
\end{align}
The same assertion holds for $R_A^{\mathrm f}\subset K_A^{\mathrm f}$
when the real condition is omitted. On the right the finite set is computed only after the local test
succeeds. If the conditions hold, such points are Zariski dense in $Y$.
\end{theorem}
\begin{proof}
The embeddings give the conditions at finite places. When real points
are required, a point over $K_A$ specializes at a real point of its
stage curve off the indeterminacy locus. A $K_A$-point is already
defined over a stage field, so there is a rational map $D_s\hto Y$.
Then $\cB(Y)\subseteq\cB(D_s)\subseteq A$.
Conversely a zero-dimensional $Y$ is $\Spec\Q$, where the assertion
reduces to integrality of rational numbers. In positive dimension use
Proposition~\ref{effectiveB} to replace the pair by a curve mapping to it
with the same finite set. That pair occurs in the first enumeration.
The point supplied there has all the required values in $R_A$ by
Proposition~\ref{domain}. Applying this argument on any nonempty
rational open proves density.
\end{proof}

\begin{corollary}\label{nonfg}
For every $A$, neither $K_A$ nor $K_A^{\mathrm f}$ is finitely generated
over $\Q$. Each contains function fields of curves of unbounded genus
having no rational point.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{section} to the Cassels--Guy surface $V$, including
the real condition and using no functions. The construction in
Lemma~\ref{newkernel} allows the section $C$ to be projective with
arbitrarily large genus. Since $\Alb(V)=0$, we get
$\cB(C)=\cB(V)=\varnothing$. But $C(\Q)=\varnothing$ since $V(\Q)$
is empty. Theorem~\ref{criterion} supplies points over both fields.
By regularity they must map to the generic point of $C$, so the fields
contain $\Q(C)$. A finitely generated regular field of transcendence
degree one would be the function field of a fixed smooth projective
curve mapping dominantly to all these curves. Riemann--Hurwitz
excludes this.
\end{proof}

\section{The two many-one degrees}\label{degrees}

\subsection{Existential formulas}
Write a quantifier-free formula in disjunctive normal form. Each
conjunction of polynomial equations and inequations defines a
constructible subset of affine space over $\Q$. For an $R_A$-point
we require the coordinate functions to take values in $R_A$. An
inequation $g\ne0$ removes a closed subset and imposes no requirement
that $g$ be a unit. For a $K_A$-point take the list of functions empty.

Stratify each constructible set over $\oQ$ into disjoint smooth
irreducible locally closed pieces, permuted by Galois. Explicitly,
separate the components of the closure on their smooth loci away
from mutual intersections, remove any boundary inside each component,
and repeat on the lower-dimensional remainder. All operations can
be made equivariant by including the finite set of conjugates at each
step. Only Galois-stable pieces can contain points over a field regular
over $\Q$. Indeed every automorphism of $\oQ/\Q$ acts on the compositum
fixing that field, and must preserve the unique piece containing the
point. Stable pieces descend effectively to $\Q$ by linear algebra on
their ideals. Covering them by affine opens is harmless.

For each retained piece $Y$ use Lemma~\ref{local} and
Proposition~\ref{effectiveB}. Discard locally insoluble pieces. By
Theorem~\ref{criterion} the remaining test is the positive formula
\begin{equation}\label{positive}
                          \bigvee_Y\,\bigwedge_{i\in\cB(Y)} P_i .
\end{equation}
An empty disjunction is false and an empty conjunction is true.
This proves the upper bound in \eqref{quartdeg} for both structures.

\subsection{A single cubic}
We give the argument for the stronger upper bound in \eqref{cubdeg}.
Here and below an integral local point for the field version means
simply a $\Qp$-point, with no restriction on valuations.

\begin{lemma}\label{singular}
Let $F$ have degree at most three and define a geometrically integral
affine hypersurface $X/\Q$. Suppose that for some $p$ there is no
smooth $\Zp$-point, where smoothness is tested on $X_{\Qp}$.
Then $X(R_A)\ne\varnothing$ if and only if the affine span of some
rationally defined geometric stratum of the singular locus lies in
$X$ and contains a $\Z$-point. The analogous statement with
$\Qp,K_A,\Q$ also holds.
\end{lemma}
\begin{proof}
Use the disjoint smooth stratification above. A putative $R_A$-point
is singular by the embedding at $p$, and belongs to a stratum $Y$
defined over $\Q$. Its local image supplies a Zariski dense set of
integral local points on $Y$ by smoothness of $Y$. The line through
any two distinct such points lies in $X$, since the restriction of
$F$ has two double zeros. The line contains infinitely many integral
points, all singular by hypothesis. Thus each first derivative of $F$
vanishes identically on it.

Homogenize each derivative to degree two. The associated symmetric
bilinear form vanishes on each pair of lifted points $(1,y)$, including
the diagonal. Hence it vanishes on their linear span. By density this
gives vanishing of all first derivatives on the affine span of $Y$.
The restriction of $F$ is constant in characteristic zero, and that
constant is zero. For a singleton the assertion is immediate.
The span is an affine linear space over $\Q$. A linear system over
$\Z$ soluble in every $\Z_p$ is soluble in $\Z$ by Smith normal form.
This applies to the span by the original $R_A$-point. The converse
is immediate, and ordinary linear elimination gives the field version.
\end{proof}

\begin{proposition}\label{upper}
There is a computable procedure taking a single integer polynomial of
degree at most three to $\bot,\top$ or one $P_{2i}$ whose truth is
equivalent to solubility over $R_A$. There is such a procedure over
$K_A$ as well. No $P_i$ is needed for degree at most two.
\end{proposition}
\begin{proof}
Treat constants directly and factor over $\Q$. A rationally irreducible
factor of degree two or three that splits geometrically is a product of
conjugate linear forms up to a scalar. Regularity forces any zero to
annihilate them all. This is a rational linear system, decidable as
in Lemma~\ref{singular}. In any nontrivial factorization over $\Q$ the
factors have degree at most two.

It remains to treat a geometrically integral hypersurface.
Test the smooth locus for local solubility using Lemma~\ref{local}.
If this fails, use Lemma~\ref{singular}. The required spans and
restrictions are computable by elimination.

If only the real test fails on the smooth locus, the proof of
Lemma~\ref{singular} works using real points in place of integral
$p$-adic points. The original embeddings at finite places still give
the Smith normal form test for the resulting span. This real test is
omitted in the second construction.

Suppose the smooth test succeeds. Homogenize to the actual degree,
and remove the space of directions in which the directional derivative
vanishes identically. This rational linear change of coordinates writes
the projective hypersurface as a cone over a hypersurface with no such
directions, allowing the vertex to be empty. Away from the vertex the
projection has affine-space fibres and is birationally a product with
an affine space. A smooth compactification thus has the Albanese
variety of a smooth model of the base.

A geometrically integral quadric is geometrically rational. For a
cubic base, a singular geometric point has multiplicity two, since a
triple point would give a further vertex direction. Projection from
a double point is birational to projective space over $\oQ$.
For a smooth base of dimension at least two,
$H^1(\cO)=0$ by the hypersurface exact sequence on projective space.
In all these cases the Albanese variety is zero. Theorem~\ref{criterion}
therefore gives a point on the smooth locus.

The remaining base is a smooth plane cubic $C$. Every point off the
vertex maps to $C$. Its isogeny class contributes at most one
index, necessarily even, to $\cB(C)$ by the proof of
Lemma~\ref{prod}, and this set equals that of the smooth
affine locus by birational invariance and Lemma~\ref{prod}. It is
computable by Proposition~\ref{effectiveB}. If the affine part of the
vertex has a point, the answer is affirmative by the linear test.
Otherwise an empty set gives an affirmative answer, and a singleton
$\{2i\}$ gives exactly $P_{2i}$. Necessity also follows by projecting any
nonvertex point to $C$ and using Theorem~\ref{criterion} with no
integrality constraints. This exhausts all cases.
\end{proof}

\subsection{The lower bounds}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For $D=R_A$ and $D=K_A$, Lemmas~\ref{affine} and \ref{prod} and
Theorem~\ref{criterion} give
\begin{equation}\label{equiv}
                    G_t\in\cT(D)\quad\Longleftrightarrow\quad
                                   \lambda(t)\in A_3 .
\end{equation}
Represent $P_{2i}$ by $G_{r_i}$ and the constants by $x^3$ and $x^3-2$,
using regularity for the negative answer. This proves \eqref{cubdeg}
with Proposition~\ref{upper}. The smooth projective assertion follows
from the same proposition. Indeed all affine points there are smooth
and an affine real point exists by restriction to a line on which the
leading cubic is nonzero.

For the odd positions, Proposition~\ref{lind} gives the local
conditions on the affine open in \eqref{quartic}. Lemma~\ref{prod}
and Theorem~\ref{criterion} give
\begin{equation}\label{oddeq}
              \exists x,y\in D\quad x^4-2y^2=p_i
                     \quad\Longleftrightarrow\quad i\in A_2 .
\end{equation}
For \eqref{indep}, first run the local test. A smooth plane cubic has
a rational hyperplane section of degree three, and a smooth plane
quartic one of degree four. By Proposition~\ref{smoothlabels} the
remaining queries \eqref{positive} involve at most one even index in
the first case and at most three odd indices in the second. The cubic
lower bound follows from \eqref{equiv} with $z=0$. For quartics combine
Lemma~\ref{quartlocal}, Proposition~\ref{smoothlabels} and
Theorem~\ref{criterion} to obtain
\begin{equation}\label{smoothsol}
        \exists x,y\in D\quad x^4-2(y^2+8)^2=p_i
                         \quad\Longleftrightarrow\quad i\in A_2 .
\end{equation}
The geometric smoothness conditions on inputs are decidable by
elimination. This proves both equivalences.

To reduce $\Ap$ to quartics write the positive formula in
disjunctive normal form. Use \eqref{equiv} for even positions and
\eqref{oddeq} for odd ones, always with fresh tuples of variables. Take a sum of squares within each conjunction and multiply
the resulting expressions over the disjuncts. A constant true or false
can be replaced by $0$ or $1$. The zero condition is equivalent to the
formula, since $K_A$ is formally real and the rings are domains.
Replace each arithmetic operation by an equation with a fresh variable
for its result, and require that the final output be zero. This gives
equations $q_1=\cdots=q_m=0$ of degree at most two. The single
polynomial $\sum_{\nu=1}^m q_\nu^2$ has degree at most four and has
exactly the required solvability property. Adding the fourth power of
a fresh variable enforces degree exactly four if desired. Together with \eqref{positive}
this proves \eqref{quartdeg}. Every transformation uses only the input
syntax and arithmetic over $\Q$ and number fields.
\end{proof}

\begin{example}\label{first}
Take $A=\varnothing$ and $A'=\{1\}$. The rings $R_A$ and $R_{A'}$
agree on every single equation of degree at most three in any number
of variables, by Proposition~\ref{upper}. Yet
\[
                         x^4-2(y^2+8)^2=97
\]
has no point over $R_A$ and a Zariski dense set of points over $R_{A'}$,
by \eqref{smoothsol} and Theorem~\ref{criterion}. The local checks
for this specific example are those in Lemma~\ref{quartlocal}.
\end{example}

\begin{corollary}\label{coprime}
For all the constructed rings and fields there is a uniform decision
procedure for affine equations with smooth projective hypersurface
closure of positive dimension in either of the following cases.
\begin{enumerate}
\item The hypersurface has dimension at least two.
\item It is a plane curve of degree prime to six.
\end{enumerate}
In these cases the prescribed local conditions suffice.
\end{corollary}
\begin{proof}
In the first case the hypersurface exact sequence gives
$H^1(\cO)=0$, hence the Albanese variety vanishes. In the second case
Proposition~\ref{smoothlabels} eliminates both parities. Apply
Theorem~\ref{criterion} on the affine chart and Lemma~\ref{local}.
\end{proof}

\begin{remark}\label{finiteonly}
For the version with only finite local conditions, \eqref{cubdeg}
and \eqref{indep} hold unchanged, and $\htp(D)\eqm\Et(D)\eqm\Ap$ for
$D=R_A^{\mathrm f},K_A^{\mathrm f}$. To combine two equations use
$u^2+v^2=0$ and iterate, with no bound on the degree. Regularity
excludes a square root of $-1$. The assertion about arbitrary sums of
squares would fail here. For example $\sum_{i=1}^4 x_i^2=-1$ has
integral local points everywhere at finite primes. At odd $p$ use two
squares modulo $p$ and lift. At $2$ take three coordinates $1,1,2$
and a square root of $-7$. The projective quadric has trivial Albanese
variety, so \eqref{criterionEq} gives a solution over $R_A^{\mathrm f}$.
\end{remark}

\begin{proposition}\label{strict}
There is a computably enumerable $A$ with $A_2=\varnothing$ for
which $\cP_3(R_A)<_{\mathrm m}\cP_4(R_A)$, and the same holds over
$K_A$. In this example the Turing degrees coincide.
\end{proposition}
\begin{proof}
We construct a computably enumerable $U$ such that
$U\times U$ does not many-one reduce to $U^{\mathrm{at}}$. Take
$A_3=U$ and $A_2=\varnothing$. Each pair is represented in $\Ap$
by $P_{2i}\wedge P_{2j}$, so Theorem~\ref{main} gives the result.

List all partial computable maps $\varphi_e$ on pairs with outputs
interpreted as atomic expressions, treating malformed outputs as false.
In order of priority meet the requirements that no $\varphi_e$ be
a total correct reduction. We describe the finite-injury construction.

Assign requirement $e$ two fresh numbers $i,j$ outside the current
enumeration and all higher priority restraints, and keep them out
while awaiting $\varphi_e(i,j)$. If the output is already true,
keep $i,j$ out permanently unless injured. If the output is false
and is neither $P_i$ nor $P_j$, put both $i,j$ into $U$ and restrain
the index of the output if it is an atom. If the output is $P_i$
or $P_j$, enumerate just that index and restrain the other. Each
action forces disagreement. Initialize all lower priority requirements
whenever a higher priority requirement chooses numbers or acts,
cancelling their restraints. Enumerated elements are never withdrawn.
At each stage visit the first finitely many requirements in priority
order with bounded simulations, increasing the bound and the number
visited without limit. After higher priorities settle, requirement $e$
chooses at most one further pair and acts at most once. Lower priorities
respect all its final restraints. Thus every total proposed reduction
fails on its final pair.
\end{proof}

\begin{corollary}\label{index}
In the uniform sequence $A=W_e$ the index sets for decidability of
each of $\cT,\cP_3,\cP_4,\htp,\Et$ are $\Sigma^0_3$-complete.
Even with $A_3=\varnothing$ fixed, the index set for decidability
of the quartic problem as $A_2=W_e$ varies is $\Sigma^0_3$-complete.
\end{corollary}
\begin{proof}
The first two truth sets have Turing degree $\deg_T(A_3)$ and the last
three have degree $\deg_T(A)$. In a standard enumeration $(W_e)$ of
computably enumerable sets the set of $e$ for which $W_e$ is computable
is $\Sigma^0_3$-complete \cite{Soare}. Taking the even part is effective,
and $W_e$ is uniformly the even part of $W_e\oplus\varnothing$.
\end{proof}

\section{Generic decision in two parameter spaces}\label{genericsec}

A partial computable procedure for membership in a set is \emph{correct}
if every answer it returns is correct. Given increasing finite boxes
exhausting the inputs, it is \emph{generic} if the proportion of unanswered
inputs tends to zero. A computable modulus is a total computable function
$m$ such that for each $j\ge1$ the proportion is at most $2^{-j}$ in
every box of bound $B\ge m(j)$. Write $\Dec,\Mod,\Gen$ for the existence
of a total decision procedure, a correct generic procedure with a
computable modulus, and a correct generic procedure, respectively.
See \cite{JS} for generic computability.

For all ternary cubics of degree exactly three use the box
$\cT_B$ of coefficient height at most $B$, where height is the maximum
of the absolute values of the coefficients. There are $20$ coefficients,
of which $10$ have degree three. Hence
\[
                    |\cT_B|=(2B+1)^{20}-(2B+1)^{10}.
\]
The discriminant of the homogenization is a nonzero polynomial in the
coefficients. A nonzero polynomial of degree $d$ has at most
$d(2B+1)^{19}$ zeros in the full box, by induction on the variables.
Thus Theorem~\ref{main}(4) gives one correct procedure for all $R_A$
with a computable $O(B^{-1})$ bound on its unanswered proportion.
The procedure works unchanged for $R_A^{\mathrm f}$.

The situation changes if the inputs are the parameters $1\le t\le B$
in \eqref{familyG}. All these equations have smooth affine zero sets
and singular projective closures.

\begin{theorem}\label{gen}
For $G_t=0$ over $R_A$, with inputs ordered by $t$, each of
$\Dec,\Mod,\Gen$ holds exactly when it holds for membership in $A_3$
with boxes $[0,B)$. In the sequence $A_3=W_e$, with $A_2$ fixed, the first two index sets
are $\Sigma^0_3$-complete and the third is $\Sigma^0_5$-complete.
All four disjoint cases
\[
 \Dec,\quad \Mod\setminus\Dec,\quad \Gen\setminus\Mod,\quad
                   \text{failure of }\Gen
\]
occur. The same holds over $K_A$ and for both finite-place variants.
\end{theorem}
\begin{proof}
By \eqref{equiv} transfer a procedure from $A_3$ via $\lambda(t)$, and
transfer in the other direction via $i\mapsto r_i$. In the first
direction the missed count up to $B$ is at most $M$ times the missed
count on $[0,B)$. In the other it is at most the missed count up to
$MB$. Thus density zero and computable moduli transfer both ways.
It remains to prove the assertions for computably enumerable sets.
We include the recursion-theoretic argument, adapting the column
construction of \cite[Sec.~4]{Yan} to ordinary integer inputs.

Correctness of a proposed procedure is $\Pi^0_2$, by checking positive
answers against eventual enumeration and negative answers against
every stage. For a given procedure genericity of the domain says that
for every $j$ there is $N$ such that for every $B\ge N$ some stage
shows at most $2^{-j}B$ outstanding computations. This is $\Pi^0_4$.
A proposed total modulus replaces the existential bound by its computed
value, with convergence included in the stage test. This gives
$\Sigma^0_5$ and $\Sigma^0_3$ as the respective upper bounds after
quantifying over indices. The bound for $\Dec$ is classical.
For $\Sigma^0_3$-hardness of $\Mod$, replace $W_e$ by
$\{a:v_2(a+1)\in W_e\}$. Every column $v_2(a+1)=i$ has positive
density, so even a generic decision procedure decides $W_e$ by searching
for a single answer in each column. A computable $W_e$ gives a total
procedure. This construction also yields failure of $\Gen$.
Encoding a noncomputable computably enumerable set on the powers of
two instead gives $\Mod\setminus\Dec$.

Here are details of the higher lower bound. Write a $\Sigma^0_5$
predicate as $\exists i\,P(x,i)$ with $P$ in $\Pi^0_4$. By completeness
of the index set of cofinite computably enumerable sets \cite{Soare},
there are uniformly computably enumerable $V_{x,r,k}$ such that
\[
   \exists i\le r\, P(x,i)\quad\Longleftrightarrow\quad
           \forall k\quad V_{x,r,k}\text{ is cofinite}.
\]
Use a computable pairing $\langle r,k\rangle$ increasing in each
coordinate, with $\langle r,k\rangle\ge\max(r,k)$. Partition the
positive integers into finite sets
\[
 I_{r,k,m}=\{a:2^m\le a<2^{m+1},\
                      v_2(a)=\langle r,k\rangle\}.
\]
For fixed $r,k$ and $m>\langle r,k\rangle$ the fraction of $[0,2^{m+1})$
occupied by this block is $2^{-\langle r,k\rangle-2}$.
The union with $r\ge J$ or $k\ge J$ lies in the multiples of $2^J$.
Leave $0$ outside the constructed set.

For each $r$, enumerate at most one block in its column. When $m$
enters $V_{x,r,k}$ permanently exclude its block unless already
enumerated. Simulate the $r$th partial procedure on all inputs of
the column. If it returns a negative answer on a block still available,
enumerate that entire block provided no earlier block in the column
has been enumerated. Dovetail these instructions in a fixed order.

If procedure $r$ is correct it cannot trigger enumeration in its
column. If $\exists i\le r\,P(x,i)$ fails, some $k$ leaves infinitely
many $m$ permanently available. A correct procedure $r$ can give
neither answer anywhere on those blocks, contrary to genericity.
Conversely, if $P(x,i_0)$ holds, the finitely many columns $r<i_0$
are decidable by a finite table of the enumerated blocks. On the
other columns wait for enumeration or permanent exclusion. In each
fixed pair $r,k$ only finitely many blocks can be missed. The bound
for the tail $r\ge J$ or $k\ge J$ now proves genericity.

Finally enumerate pairs $(\psi_r,m_r)$ of a partial procedure and
a proposed modulus. Use columns $v_2(a)=r$ for positive $a$ and dyadic
blocks as above, with $r$ in place of $\langle r,k\rangle$. Set
$j=r+3$. At steps $s=r+1,r+2,\ldots$ test whether $m_r(j)$ has halted
within $s$ steps with value at most $2^{s+1}$. Permanently exclude
the block of exponent $s$ if the test fails. At the first success
select that block and exclude every other block in the column.
Exclude the initial blocks of exponent at most $r$ as well.
Enumerate the selected block just if $\psi_r$ gives a negative answer
somewhere on it. All instructions are effective. Waiting for exclusion
or enumeration misses at most one finite block per column, a set of
density zero by the same tail estimate. If $m_r$ is total and $\psi_r$
correct, a block is selected and entirely missed. Its fraction
$2^{-r-2}$ at $B=2^{s+1}\ge m_r(j)$ exceeds $2^{-j}$. This gives
$\Gen\setminus\Mod$. The empty set gives $\Dec$.
\end{proof}

\begin{corollary}\label{genprime}
On the same ring, with inputs all rational primes in increasing order,
the problem
\[
                   x^4-2(y^2+8)^2=p
\]
has each of the three properties $\Dec,\Mod,\Gen$ exactly when
membership in $A_2$ has it. Consequently the four disjoint cases
in Theorem~\ref{gen} can be prescribed independently for the two
one-parameter families. The statement holds over the corresponding
fields as well.
\end{corollary}
\begin{proof}
For $p\in\Pi$ use \eqref{smoothsol}. Outside $\Pi$ one
needs only the local test. Indeed for every odd $p$ the same plane
quartic is smooth over $\Q$ and the three discriminant valuations in
Lemma~\ref{threefactors} are still $3,2,3$ at $p$. All $J_{p_i}$
have good reduction there. Hence the finite set of the curve, when
defined, is empty by the degree-four argument of
Proposition~\ref{smoothlabels}. At $p=2$ the curve is a fixed smooth
plane quartic with good reduction at all $p_i$ since $p_i\nmid 130$.
The same conclusion holds.

Among the first $B$ primes let $m(B)$ count those in $\Pi$.
This function is computable and $m(B)/B\to165/4096$. A procedure
on indices of $\Pi$ transfers to all primes by deciding the
complementary inputs. Conversely restrict any procedure to the
subsequence. If $b(n)$ is the position of its $n$th member, with
positions starting at one, then $b(n)\le Cn$ for some fixed integer
$C$. Thus in the restriction the unanswered proportion is at most
$C$ times the original proportion at $b(n)$. In the forward direction
it is at most the proportion at $m(B)$ once $m(B)>0$. These bounds
preserve both density zero and existence of computable moduli, since
$b$ is computable. Independence follows by choosing $A_2,A_3$
separately.
\end{proof}

\section{Uniform decision and the integers}\label{maxsec}

Let $\cE$ be the class of computably presented characteristic-zero
Euclidean domains with computable Euclidean division such that
$\Z/m\Z\to R/mR$ is an isomorphism for every $m\ge1$. Presentations
are given by program indices, with membership in $\cE$ promised.
None of the conclusions below assumes that every ring in $\cE$
arises from our construction.

\begin{proposition}\label{maximum}
Set $R_* = R_{\N}^{\mathrm f}$. For each $R\in\cE$,
\[
                   \Et(\Z)\ \subseteq\ \Et(R)\
                             \subseteq\ \Et(R_*).
\]
Both bounds are attained, and the upper set is decidable. If $\Frac R$
is algebraic over $\Q$, then $R=\Z$ under the natural inclusion.
\end{proposition}
\begin{proof}
For every prime $p$, $pR$ is a proper prime ideal. A Euclidean domain
is a principal ideal domain, so $\bigcap_jp^jR=0$ by factorization.
The compatible inverse limit gives embeddings $R\hookrightarrow\Zp$
and $\Frac R\hookrightarrow\Qp$. An element of $\Frac R$ algebraic
over $\Q$ generates a number field embedding into all $\Qp$. A
nontrivial such field is impossible. Indeed the transitive Galois
action on its embeddings has a derangement, since the average number
of fixed points is one and the identity fixes more than one.
Chebotarev's theorem \cite{Neu} gives an unramified prime with that
Frobenius class, precluding a degree-one place. Thus $\Frac R$ is
regular over $\Q$. If it is algebraic it equals $\Q$ and
$R\subseteq\Q\cap\bigcap_p\Zp=\Z$, where the intersection is taken
via the rational embeddings.

An existential witness in $R$ lies in a rationally defined smooth
geometric stratum by regularity. Its images in all $\Zp$ give the
local conditions on that same stratum. In \eqref{criterionEq} for
$R_*$ every finite subset of $\N$ is allowed, so the stratum supplies
a witness there. The lower inclusion follows from the embedding of
$\Z$. Decidability of the upper set follows from \eqref{positive}.
\end{proof}

This also explains the dimension in Theorem~\ref{main}. In transcendence
degree zero there is only the integer ring in this class. In
transcendence degree one all computably enumerable Turing degrees occur.

Let $(\theta_a)$ be any computable list of existential sentences with
integer coefficients, including as special cases single equations.
Define
\[
        \Delta=\{a:R_*\models\theta_a,\quad\Z\not\models\theta_a\}.
\]
A uniform partial procedure takes both a ring index and $a$ and is
required to be correct on all promised presentations.

\begin{theorem}\label{gap}
There is a uniform correct partial procedure with unanswered set exactly
$\Delta$ on every presentation. For any uniform correct partial procedure
there exists a single computable presentation of $\Z$ on which its
unanswered set contains all of $\Delta$.
\end{theorem}
\begin{proof}
Reject when the decidable upper test fails. Otherwise search for an
integer witness and accept upon finding one. Proposition~\ref{maximum}
gives the first assertion.

For the second, construct uniformly in $e$ a presentation $S_e$ equal
up to isomorphism to $\Z$ if machine $e$ never halts on its own index,
and to $R_*$ otherwise. Here are details ensuring uniformity even for
division. Use a computable enumeration of $\Z$ without repetition and
an enumeration of $R_*\setminus\Z$ without repetition. The latter is
computable because a function on a stage curve is constant exactly
when its differential is zero in characteristic zero, and the only
integral rational constants are integers. In the presentation on
$\N$ use the integer enumeration until halting is observed, then
alternate the remaining integers with the nonintegers, beginning with
a fixed integer prefix containing $0,1$. A name can be decoded with
a bounded simulation. Compute operations in $R_*$ and search for the
output name. If there is no switch the operations on integers have
integer outputs, including the least nonnegative remainder division of
Proposition~\ref{domain}. Thus the searches always terminate.

Dovetail the proposed procedure on the index of $S_e$ and all $a$ for
which $R_*\models\theta_a$. The set of $e$ for which some negative
answer occurs is computably enumerable and contains no halting index.
It cannot contain every nonhalting index. Choose a nonhalting $e$
outside this set. For this one copy of $\Z$ no negative answer occurs
on $\Delta$, and a positive answer there would be false.
\end{proof}

\begin{corollary}\label{gapcor}
For any computable finite boxes exhausting the list, uniform generic
decision on every promised presentation is possible exactly when
$\Delta$ has density zero. The version with a computable modulus holds
exactly when the density has a computable modulus. For a single fixed
sentence the truth problem on promised ring indices is constant true,
constant false, or computably enumerable complete under many-one
reductions on the promise, according as the sentence holds in $\Z$,
fails in $R_*$, or belongs to the difference.
\end{corollary}
\begin{proof}
For the density statements use the same presentation for all omitted
inputs in Theorem~\ref{gap}. In the third case of the last assertion,
$S_e$ satisfies the sentence exactly when $e$ halts. The upper bound
is enumeration of witnesses.
\end{proof}

\subsection{Smooth cubic surfaces and integral points}
On the set of ternary cubics with smooth projective closure,
Theorem~\ref{main} and Remark~\ref{finiteonly} identify the difference
$\Delta$ precisely with
\begin{equation}\label{fail}
    X_F(\Zp)\ne\varnothing\ \text{for every prime }p,\qquad
                           X_F(\Z)=\varnothing ,
\end{equation}
where $X_F$ is the affine hypersurface $F=0$. A real point is automatic.
The same identification holds for all inputs up to the discriminant
locus of relative size $O(B^{-1})$. Hence on the full coefficient boxes
the density-zero question and its version with a computable modulus
are equivalent to the corresponding questions for \eqref{fail} on
smooth projective closures, with counts divided by $|\cT_B|$.

We record a quantitative lower bound within this smooth locus. We count
equations in the indicated coordinates. Elsenhans and Jahnel \cite{EJ}
prove Zariski density of projective Hasse failures in moduli. The next
argument works inside a single rational projective isomorphism class
and also imposes affine integral conditions at all finite places.

\begin{theorem}\label{count}
There is a constant $c>0$ such that for all sufficiently large $B$ at
least $c B^{16/3}$ distinct primitive ternary cubics in $\cT_B$ have
smooth projective closure,
a $\Zp$-point for every $p$, and no projective rational point.
Every uniform correct partial decision procedure over $\cE$ misses
at least this many inputs on one presentation of $\Z$, simultaneously
for all sufficiently large $B$.
\end{theorem}
\begin{proof}
Write $H(X,Y,Z,W)=5X^3+9Y^3+10Z^3+12W^3$ for the equation of $V$.
For an integral $4$ by $4$ matrix $M$ with columns $m_i$, put
\begin{align*}
 F_M(x,y,z)&=H(m_1x+m_2y+m_3z+m_4),\\
 Q(M)&=\operatorname{disc}\big(H(m_1x+m_2y+m_3z)\big).
\end{align*}
The discriminant is that of a ternary form. It is nonzero as a
polynomial, by using the first three coordinate vectors. Moreover
$Q$ and $\det M$ are relatively prime over $\Q$, since the determinant
is irreducible and $Q$ is independent of $m_4$.

Choose a sufficiently large fixed $p_0$. For each $p\le p_0$, take a
primitive local vector $v$ representing a $\Qp$-point of $V$.
Such points exist by \eqref{family}. Prescribe an invertible residue
matrix modulo $p$ with last column $v\bmod p$. For every lift $M$,
$M^{-1}v$ has last coordinate a unit, giving a $\Zp$-point of $F_M=0$
after scaling. The polynomial is primitive at $p$ because $H$ is
primitive and the change of homogeneous variables is invertible.

For all $p>p_0$ exclude only the simultaneous congruences
\[
                      \det M=Q(M)=0\pmod p .
\]
If $M$ is invertible modulo $p$, the smooth cubic surface has
$p^2+O(p^{3/2})$ points and at most $O(p)$ on the hyperplane removed
by dehomogenization. These estimates are uniform by Lang--Weil and
the degree bound. A smooth affine point lifts. If the determinant
vanishes, then $Q(M)\ne0\bmod p$ implies that the first three columns
have rank three and their plane section is a smooth cubic curve.
The last column belongs to their span. Pick a nonzero vector
representing a rational point on this plane cubic, which exists by
the Hasse bound. Translating the three coordinates by the coefficients
of the last column gives a smooth affine zero of $F_M$ modulo $p$,
which again lifts. In both cases $F_M$ is nonzero modulo $p$.

The density of the excluded residues is $O(p^{-2})$ by coprimality
and the degree bound, after enlarging $p_0$. The product of the
allowed proportions is therefore positive, including the fixed
conditions at the small primes. The coprime polynomial sieve
\cite[Lemma~5.1]{Sieve} makes the upper density of matrices excluded
by some prime above $L$ tend to zero as $L\to\infty$. Applying the
Chinese remainder theorem up to $L$ and then letting $L$ increase
gives $\gg T^{16}$ matrices of sup norm at most $T$. Discarding
the $O(T^{15})$ matrices with determinant zero over $\Q$ does not
change this order.

For each remaining $M$ the projective cubic is isomorphic to $V$,
so is smooth and has no rational point. Equality of two $F_M$ implies
equality of their homogenizations, hence gives a linear automorphism
of $H$. This group is finite. Indeed the Hessian determinant of $H$
is a nonzero multiple of $XYZW$, so the automorphism permutes the
coordinate hyperplanes. For each permutation the diagonal factors
satisfy four prescribed cubic equations. The multiplicity is bounded
independently of $T$. The height is $O(T^3)$, and the restriction of
$H$ to the first three columns is nonzero since a smooth cubic surface
contains no plane. Taking $T$ a sufficiently small constant times
$B^{1/3}$ proves the count. The last claim follows from
Theorem~\ref{gap} and \eqref{fail}.
\end{proof}

\subsection{A criterion using certified negative instances}\label{certsec}
We give a complementary statement for a \emph{fixed} ring. It includes
$\Z$ and makes no assumption about the density of integral Hasse
failures. Let $\mathcal U$ consist of the ternary cubics whose
projective closures are smooth. For $R\in\cE$ write
\[
                 \mathcal I_R=\mathcal U\setminus\cT(R).
\]
The following is a version of the affine substitution criterion of
\cite[Theorem~A]{YanInt} for rings with the same congruence quotients.
On this locus one can use finiteness of the projective automorphism
group to give a short counting proof.

\begin{theorem}\label{cert}
For a fixed $R\in\cE$, solubility over $R$ on $\mathcal U$ is decidable
if and only if there is a computably enumerable set
$N\subseteq\mathcal I_R$ such that
\begin{equation}\label{few}
       \liminf_{B\to\infty}
       \frac{|(\mathcal I_R\setminus N)\cap\cT_B|}
                           {B^3\log B}=0 .
\end{equation}
\end{theorem}
\begin{proof}
Necessity follows by taking $N=\mathcal I_R$. For sufficiency, fix
$F\in\mathcal U$. Enumerate integer matrices $M$ of nonzero determinant
and integer vectors $b$ such that $F(Mx+b)\in N$. Each pair excludes
the coset $b+MR^3$ from containing a zero of $F$. For
$d=|\det M|$ this coset is determined modulo $d$, since
$dR^3\subseteq MR^3$. Its residue description over $R$ is exactly
the one over $\Z$ by the natural isomorphism of quotients.

At each stage test whether the finitely many excluded congruences
cover all triples modulo the least common multiple of their moduli.
If so, reject. Simultaneously search for a zero in $R^3$.
If neither search terminates, $F$ is insoluble and compactness gives
$\xi\in\widehat\Z^3$, with $\widehat\Z=\prod_p\Zp$, outside all
excluded cosets. Every transform with
$\xi\in b+M\widehat\Z^3$ must then lie in $\mathcal I_R\setminus N$.
Indeed a solution of the transform would give a solution of $F$, and
an invertible rational affine change preserves projective smoothness.

We count such transforms uniformly in $\xi$. Let $L$ be large and
write the columns of $M$ as $u,v,w$. Choose $u,v$ in boxes of side
$\delta L$ about $Le_1,Le_2$ respectively, for a sufficiently small
fixed $\delta>0$. There are $\gg L^6$ choices. The linear form
$\ell(w)=\det(u,v,w)$ has third coefficient between $L^2/2$ and
$2L^2$, and the other coefficients are $O(\delta L^2)$.
For each dyadic $r$ with $16\le r\le L/16$, impose
\[
                   L^2r\le\ell(w)<2L^2r .
\]
For every $|w_1|,|w_2|\le L/4$ the admissible interval for $w_3$
has length at least $r/2$ and lies in $[-2L,2L]$, for small enough
$\delta$. Thus we have $\gg L^8r$ matrices at this scale, with disjoint
determinant intervals.

For each $M$ the possible integer $b$ form one translate of $M\Z^3$,
by reduction modulo $d$. Its translates of the fundamental
parallelepiped $M[0,1)^3$ tile $\mathbb R^3$, and the parallelepiped
lies in $[-6L,6L]^3$. The tiles meeting $[-L,L]^3$ therefore have
base points in $[-7L,7L]^3$ and number at least $(2L)^3/d\gg L/r$.
The total number of pairs is $\gg L^9\log L$.

Two pairs giving the same polynomial differ by an affine symmetry of
$F$. These form a finite group, since they inject into the projective
automorphism group of a smooth cubic surface. For the latter, an
automorphism fixing all $27$ lines descends after contraction of six
skew lines to a projective transformation fixing six points in general
position, hence is the identity \cite{Manin}. The height of a transform
is at most $C_F L^3$ for a fixed $C_F>0$. Taking
$L=\lfloor(B/C_F)^{1/3}\rfloor$ gives $\gg_F B^3\log B$ distinct
omissions for every sufficiently large $B$, contradicting \eqref{few}.
\end{proof}

For $R=\Z$, rejecting exactly the inputs that fail a finite-place test
leaves at least the family in Theorem~\ref{count} uncertified.
Consequently this particular choice of $N$ cannot satisfy \eqref{few}.
It is important here that Theorem~\ref{cert} allows arbitrary sound
negative certificates, including ones obtained from global arguments.

\subsection{The Markoff family}
Return to $F_k=x^2+y^2+z^2-xyz-k$ with $k\in\Z$.
The projective closure is smooth for $k\ne0,4$. At infinity the three
pairwise products must vanish at a singular point, while the derivative
in the homogenizing variable is $x^2+y^2+z^2$, which then cannot
vanish. In the affine chart the equations $2x=yz$, $2y=xz$, $2z=xy$
give the origin or $x^2=y^2=z^2=4$, $xyz=8$. Both exceptional parameters
have integer points. Thus $\Delta$ in this family consists exactly
of integral Hasse failures. By Ghosh and Sarnak
\cite[Proposition~6.1 and Theorem~1.2]{GS} and Mishra
\cite[Theorem~1.1]{Mishra},
\begin{align*}
 R_*\models\exists x,y,z\ F_k=0
 &\ \Longleftrightarrow\
     k\not\equiv3\pmod4,\quad k\not\equiv\pm3\pmod9,\\
 \frac{\sqrt B}{\sqrt{\log B}}
 &\ \ll\ \#\{k\in\Delta:|k|\le B\}
                 \ \ll_\epsilon\ \frac{B}{(\log B)^{2-\epsilon}}
\end{align*}
for every fixed $0<\epsilon<1$ and $B\ge 2$, with the lower bound
understood for sufficiently large $B$.
Together with Theorem~\ref{gap}, these estimates bound the optimal
number of omissions forced on a presentation of $\Z$. In particular
a uniform generic procedure with a computable modulus exists for
the Markoff parameters. For existence one may fix an integer exceeding
the implied constant at $\epsilon=1/2$ and enlarge it for the initial
range. This does not give a numerical value for that constant.

\begin{example}\label{minusfour}
Already the single equation $x^2+y^2+z^2-xyz=-4$ has a computably
enumerable complete truth problem on the promised indices in $\cE$.
At odd primes put $x=0$, represent $-4$ by two squares modulo $p$,
and lift. At $2$ lift $(1,1,0)$ using the derivative in $z$.
For an integral solution the product is positive. Changing two signs
and permuting, take $0<x\le y\le z$ with minimal sum. The other root
$xy-z=(x^2+y^2+4)/z$ is a positive integer, so $z\le xy/2$.
The equation rules out $x\le2$ because $y^2+z^2\ge2yz$.
The quadratic in the last variable is decreasing up to $xy/2$,
hence its value at $y$ is nonnegative. This gives
$(x-2)y^2\le x^2+4$, forcing $x=y=3$. The discriminant is then
$-7$. Corollary~\ref{gapcor} applies.
\end{example}

\section{Further questions}\label{questions}

Theorem~\ref{gap} identifies a precise density problem over $\Z$.
Among all coefficient vectors in $\cT_B$, do the smooth projective
closures satisfying \eqref{fail} have density zero? A positive answer
would give a uniform generic decision procedure over $\cE$.
The lower bound in Theorem~\ref{count} is compatible with this possibility.
Even a positive answer with a computable modulus would still leave the
decision problem for each individual integral equation.

A second question concerns finite generation. The construction passes
through an infinite sequence of finite extensions of a one-variable
function field. Corollary~\ref{nonfg} excludes finite generation even if both sets of
parameters are empty. It remains
to determine what restrictions finite generation places on the cubic
problem for other members of $\cE$.

Finally, the lower bound for cubics here uses affine cylinders. It is
natural to ask which degrees can be realized by equations with smooth
projective closure when the congruence quotients are fixed and the
construction of the ring is allowed to vary. In the rings of
Theorem~\ref{main} the answer for this restricted input is always
computable. Theorem~\ref{gap} concerns a separate quantifier, namely
uniformity in a presentation of the ring.

\section*{Disclosure of AI use}
While studying the Markoff equation, the author became interested in
Hilbert's tenth problem for general ternary cubic equations. The author
used OpenAI's ChatGPT to explore this question, develop the constructions
and mathematical arguments in this paper, search for related literature,
and draft and typeset the manuscript. This assistance included the
formulation of statements and the generation of proofs.

\end{document}